\documentclass[a4paper,10pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{claim}{Claim}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ord}{ord}
\newcommand{\A}{\mathcal A}
\newcommand{\D}{\mathsf D}
\newcommand{\Lset}{\mathsf L}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\hgt}{\mathsf h}
\newcommand{\vg}{\mathsf v}

\newcommand{\R}{\mathbb R}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\B}{\mathcal B}
\newcommand{\F}{\mathcal F}

\begin{document}
\title[The catenary degree of $C_m^2$]{The catenary degree of homocyclic groups of rank two}
\author{Wenkai Yang}
\address{Center for Combinatorics \\ Nankai University, Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}
\subjclass[2020]{Primary 11B30; Secondary 20K01, 20M13}
\renewcommand{\keywordsname}{Keywords}
\keywords{Finite abelian group, catenary degree, set of distances, length set, minimal zero-sum sequence, subsequence sums}
\date{}

\begin{abstract}
Let $G=C_m\oplus C_n$ with $2\le m\mid n$.
In their 2011 paper on the catenary degree of Krull monoids, Geroldinger, Grynkiewicz, and Schmid introduced the invariant $\daleth(G)$.
It is the largest integer $k\ge3$ for which there is a product of two minimal zero-sum sequences over $G$ having a factorization of length $k$ but none of length $l$ with $2<l<k$.
In case $m<n$, it is known that $\daleth(G)=n$.
In the present paper we prove that, for $2\le m\le10$ and for all sufficiently large $m$, $\daleth(C_m\oplus C_m)=m$ if $m$ is odd and $\daleth(C_m\oplus C_m)=m+1$ if $m$ is even.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $G$ be a finite abelian group with $|G|\ge 3$ and let $\B(G)$ be the monoid of zero-sum sequences over $G$.
The set $\A(G)$ of irreducible elements of $\B(G)$ consists of all minimal zero-sum sequences over $G$, that is, all nonempty zero-sum sequences having no proper nonempty zero-sum subsequence.
Every nontrivial $S\in\B(G)$ has a factorization into minimal zero-sum sequences, and its \emph{length set} is $\Lset(S)=\{k\in\N\colon S=W_1\cdot \ldots \cdot W_k\ \text{with}\ W_1,\ldots,W_k\in\A(G)\}$, where $\N$ denotes the set of positive integers.
We set $\Lset(1)=\{0\}$ and denote by $\mathcal L(G)=\{\Lset(S)\colon S\in\B(G)\}$ the \emph{system of length sets} of $G$.
The \emph{set of distances} $\Delta(G)$ consists of all successive distances occurring in length sets of $G$.

The \emph{catenary degree} $\mathsf c(G)$ is the smallest nonnegative integer $N$ with the following property.
For every $S\in\B(G)$, any two factorizations of $S$ can be joined by a chain of factorizations of $S$ such that, in each step, at most $N$ factors are replaced by at most $N$ new factors.
In their study of the catenary degree of Krull monoids, Geroldinger, Grynkiewicz, and Schmid \cite{Ge-Gr-Sc11a} introduced the invariant
\[
 \daleth(G)=\max\big\{\min(L\setminus\{2\})\colon 2\in L\in\mathcal L(G)\big\}\,,
\]
where $\min\emptyset=0$.
Thus $\daleth(G)$ is determined by the length sets of products of two minimal zero-sum sequences.
For groups of rank two the three invariants are related as follows.

\begin{lemma}\label{lem:catenary}
Let $G=C_m\oplus C_n$ with $2\le m\mid n$.
Then $\daleth(G)=2+\max\Delta(G)=\mathsf c(G)$.
\end{lemma}
\begin{proof}
The inclusion $\B(G)\hookrightarrow\F(G)$ into the free abelian monoid with basis $G$ is a divisor theory with class group $G$ and a prime divisor in each class.
Since the Davenport constant of $G$ is $1+(m-1)+(n-1)$ by \cite[Theorem~3.1]{Ga-Ge06a}, the assertion follows from \cite[Corollary~4.1 and Part~1 of the subsequent remark]{Ge-Gr-Sc11a}.
\end{proof}

For $G=C_m\oplus C_n$ with $2\le m\mid n$, Geroldinger, Grynkiewicz, and Schmid \cite[Proposition~4.1, Part~3]{Ge-Gr-Sc11a} proved that $\daleth(G)\ge\max\{n,1+\lfloor m/2\rfloor+\lfloor n/2\rfloor\}$.
By Lemma~\ref{lem:catenary}, the question whether equality holds is the rank two case of Schmid's problem on the maximum of the set of distances \cite[Problem~5.7 of the preprint arXiv:1511.08080]{Sc16a}.
In case $m<n$, equality holds by \cite[Theorem~1.3]{Ya26}.
For $m=n$ the problem reads as follows.

\begin{conjecture}\label{conj:square}
For every integer $m\ge2$, we have $\daleth(C_m^2)=2\lfloor m/2\rfloor+1$.
\end{conjecture}

Let $G=C_m^2$ with $m\ge2$.
The lower bound for $\daleth(G)$ follows from the existence of a $U\in\A(G)$ with $\Lset(U(-U))=\{2,2\lfloor m/2\rfloor+1\}$, where $-U$ is the sequence of the negatives of the terms of $U$.
In the present paper we show that this bound is best possible for products of the form $U(-U)$.
For arbitrary products of two minimal zero-sum sequences we prove Conjecture~\ref{conj:square} for $2\le m\le10$ and for all sufficiently large $m$.

\begin{theorem}\label{th:exact}
\begin{enumerate}
\item For every integer $m\ge2$ and $G=C_m^2$ we have
\[
 \max_{U\in\A(G)}\min\big(\Lset(U(-U))\setminus\{2\}\big)=2\lfloor m/2\rfloor+1.
\]
\item There exists an integer $m_0\ge11$ such that for every integer $m$ with $2\le m\le10$ or $m\ge m_0$ and $G=C_m^2$ we have
\[
 \daleth(G)=\mathsf c(G)=
 \begin{cases}
 m&\text{if $m$ is odd},\\
 m+1&\text{if $m$ is even}.
 \end{cases}
\]
\end{enumerate}
\end{theorem}

Since $\Delta(G)$ is an interval with minimum one by a result of Geroldinger and Yuan \cite{Ge-Yu12a}, Lemma~\ref{lem:catenary} and Part~2 of Theorem~\ref{th:exact} imply that $\Delta(G)=[1,2\lfloor m/2\rfloor-1]$ for the same values of $m$.

Let $U,V\in\A(G)$ with $|\Lset(UV)|\ge2$.
If $m$ is odd, then Conjecture~\ref{conj:square} implies that $UV$ has a factorization of length in $[3,m]$.
For even $m$ this need not be the case.
For all sufficiently large $m$ we characterize the products $UV$ having no such factorization.

\begin{theorem}\label{th:inverse}
Let $m$ be sufficiently large, $G=C_m^2$ and $U,V\in\A(G)$.
If $k=\min(\Lset(UV)\setminus\{2\})>m$, then $m=2t$ for some integer $t$ and there is a basis $(x,y)$ of $G$ such that
\begin{equation}\label{eq:inverse}
 U=x^t y^t\big(t(x+y)\big),\qquad V=-U .
\end{equation}
Moreover, $\Lset(UV)=\{2,m+1\}$.
\end{theorem}

In Section~\ref{sec:pre} we prove Part~1 of Theorem~\ref{th:exact} and, with the help of a finite calculation, Part~2 for $2\le m\le10$ (Proposition~\ref{small:exact}).
Both proofs are based on an estimate for the number of short zero-sum subsequences (Lemma~\ref{lem:torsion}).

For the proof of Theorem~\ref{th:inverse} we consider a factorization $UV=W_1\cdot \ldots \cdot W_k$ chosen as in Section~\ref{sec:plane}.
By means of a representation in the integer plane (Theorem~\ref{th:main}), we show in Section~\ref{sec:basis} that, for some basis $(x,y)$ of $G$, each of $x(-x)$ and $y(-y)$ occurs at least $cm$ times among the $W_i$, where $c>0$ is an absolute constant.
Finally, in Section~\ref{sec:axes} we study the remaining factors and complete the proofs of Theorems~\ref{th:inverse} and~\ref{th:exact}.

\section{Zero-sum sequences and factorizations of length two}\label{sec:pre}

For $a,b\in\R$, let $[a,b]=\{j\in\Z\colon a\le j\le b\}$ be the discrete interval between $a$ and $b$.
Let $G$ be an additive, finite abelian group.
The elements of the free abelian monoid $\F(G)$ are called \emph{sequences} over $G$, and the trivial sequence $1$ is the sequence with no terms.
If
\[
 S=g_1\cdot \ldots \cdot g_\ell=\prod_{g\in G}g^{\vg_g(S)}\in\F(G)
\]
is a sequence over $G$, then $\vg_g(S)$ is the \emph{multiplicity} of $g$ in $S$, $|S|=\ell$ is the \emph{length} of $S$, and $\supp(S)=\{g\in G\colon \vg_g(S)>0\}$ is the \emph{support} of $S$.
Moreover,
\begin{itemize}[leftmargin=6mm,labelsep=1.5mm,itemsep=1pt,parsep=0pt,topsep=3pt]
\item $\sigma(S)=\sum_{i=1}^\ell g_i=\sum_{g\in G}\vg_g(S)g$ is the \emph{sum} of $S$, with $\sigma(1)=0$,
\item $S_{G_0}=\prod_{g\in G_0}g^{\vg_g(S)}$ is the subsequence of $S$ consisting of the terms in $G_0$, for $G_0\subseteq G$,
\item $\hgt(S)=\max\{\vg_g(S)\colon g\in G\}$ is the \emph{maximum multiplicity} of $S$,
\item $\Sigma(S)=\{\sigma(T)\colon 1\ne T\mid S\}$ is the set of subsequence sums,
\item $\Sigma^*(S)=\Sigma(S)\cup\{0\}$, and
\item $\Sigma_{=j}(S)=\{\sigma(T)\colon T\mid S,\ |T|=j\}$ for $j\in\N_0=\N\cup\{0\}$.
\end{itemize}
If $T\mid S$, then $T$ is called a subsequence of $S$ and $ST^{-1}$ its complementary subsequence.
When counting subsequences by their sets of indices, we distinguish the indices of equal terms (see, e.g., \cite[Section~2]{Ga-Ge07a}).
For $S,T\in\F(G)$ we have $\vg_g(\gcd(S,T))=\min\{\vg_g(S),\vg_g(T)\}$ for all $g\in G$.
If $\varphi\colon G\to G_1$ is a map, then $\varphi(S)=\varphi(g_1)\cdot \ldots \cdot\varphi(g_\ell)$ and, in particular, $-S=(-g_1)\cdot \ldots \cdot(-g_\ell)$.
The sequence $S$ is called \emph{zero-sum free} if $0\notin\Sigma(S)$.
The \emph{Davenport constant} $\D(G)=\max\{|U|\colon U\in\A(G)\}$ is the maximal length of a minimal zero-sum sequence over $G$.

\begin{lemma}\label{lem:known}
If $G=C_m^2$ with $m\ge2$, then $\D(G)=2m-1$.
If $H$ is a finite cyclic group, then $\D(H)=|H|$.
\end{lemma}
\begin{proof}
Both assertions follow from \cite[Theorem~3.1]{Ga-Ge06a} (see also \cite[Theorem~2.4]{Ga-Ge-Sc07a}), since the maximal length of a zero-sum free sequence over $G$ is $\D(G)-1$.
Indeed, if $U\in\A(G)$ and $g\mid U$, then $Ug^{-1}$ is zero-sum free and, conversely, $T\cdot(-\sigma(T))\in\A(G)$ for every zero-sum free sequence $T$.
\end{proof}

For $a\in\N$ with $a\ge\exp(G)$, let $\mathsf s_{\le a}(G)$ denote the smallest integer $\ell$ such that every sequence over $G$ of length at least $\ell$ has a nontrivial zero-sum subsequence of length at most $a$.
For $G=C_m^2$ with $m\ge2$ we have $\mathsf s_{\le m}(G)=\eta(G)=3m-2$ (see \cite[Theorem~2.2, Part~1]{Ga-Ho-Sc-Th07a}).

\begin{lemma}\label{lem:shortbound}
Let $G=C_m^2$ with $m\ge2$ and let $a\in[m,2m-1]$.
Then $\mathsf s_{\le a}(G)=2\D(G)-a$.
\end{lemma}
\begin{proof}
For $a=\D(G)$ the assertion follows from the definition of the Davenport constant.
If $m\le a<\D(G)$, the assertion follows from a result of Wang and Zhao \cite[Theorem~2]{Wa-Zh17a}, with $k=\D(G)-a\in[1,m-1]$ (see also \cite[Lemma~2.3(iv) of the preprint arXiv:2506.21383v2]{Zh-Ho26a}).
\end{proof}

\begin{lemma}\label{lem:multiple}
Let $G=C_m^2$ with $m\ge2$ and let $S\in\F(G)$ with $|S|=3m-2$.
Then there exists a zero-sum subsequence $T\mid S$ with $|T|\in\{m,2m\}$.
\end{lemma}
\begin{proof}
By \cite[Theorem~5.2]{Ge-Gr-Sc11b} with $d=m$, there exists a nontrivial zero-sum subsequence $T\mid S$ with $m\mid |T|$, whence $|T|\in\{m,2m\}$.
The assertion also follows from \cite[Theorem~3.7, Part~2]{Ga-Ge03a} and Reiher's proof of Kemnitz's conjecture \cite{Re07a}.
\end{proof}

In what follows, let $G=C_m^2$ with $m\ge2$.
By a result of Fan and Geroldinger \cite[Proposition~3.3]{Fa-Ge19a}, the positive values of $\min(\Lset(UV)\setminus\{2\})$ with $U,V\in\A(G)$ form the interval $[3,\daleth(G)]$ (see also \cite[Theorem~4.1]{Ge-Zh19a}).
We establish the lower bound in Theorem~\ref{th:exact} with $V=-U$.
Let $(e_1,e_2)$ be a basis of $G$.
If $m$ is odd, then $e_1^m,(-e_1)^m$, and $e_1(-e_1)$ are the only minimal zero-sum sequences over $\{e_1,-e_1\}$, whence $\Lset(e_1^m(-e_1)^m)=\{2,m\}$.

Suppose that $m=2d$ and let $z=d(e_1+e_2)$.
Then $U=e_1^d e_2^d z\in\A(G)$ and we assert that $\Lset(U(-U))=\{2,m+1\}$.
Indeed, $e_1^d e_2^d$ is zero-sum free and the only subsequence of $e_1^d e_2^d$ with sum $-z$ is $e_1^d e_2^d$ itself.
Let $W\in\A(G)$ with $W\mid U(-U)$ and $|W|>2$.
Since $(e_1,e_2)$ is a basis and $\ord(z)=2$, we have $\vg_z(W)=1$.
For $i\in[1,2]$, the difference between the numbers of terms of $W$ from $e_i^d$ and $(-e_i)^d$ belongs to $[-d,d]$ and is congruent to $d$ modulo $2d$.
Thus $W=(\epsilon_1e_1)^d(\epsilon_2e_2)^d z$ with $\epsilon_1,\epsilon_2\in\{1,-1\}$, whence $U(-U)W^{-1}=-W\in\A(G)$.
Since $U(-U)$ is also a product of $m+1$ minimal zero-sum sequences of length two, the assertion follows.

In order to prove the upper bounds, we study factorizations
\begin{equation}\label{eq:main}
 S=UV=W_1\cdot \ldots \cdot W_k,\qquad
 k=\min(\Lset(S)\setminus\{2\})>m,\qquad U,V,W_i\in\A(G).
\end{equation}
Let $E=U(-V)$.
We call the $W_i$ in \eqref{eq:main} the indexed factors and refer to factors of length two and three as pairs and triples.
For $W\in\A(G)$ and $J\subseteq[1,k]$, let
\[
 n(W)=|\{i\in[1,k]\colon W_i=W\}|\quad\text{and}\quad W_J=\prod_{i\in J}W_i\,,
\]
where $W_\emptyset=1$.

For every factorization $S=W_1\cdot \ldots \cdot W_\ell$ of length $\ell\ge3$ we have
\[
 W_i=X_iY_i,\qquad U=X_1\cdot \ldots \cdot X_\ell\quad\text{and}\quad V=Y_1\cdot \ldots \cdot Y_\ell
\]
with $X_i,Y_i\ne1$ for all $i\in[1,\ell]$.
Indeed, if $W_i\mid U$, then $W_i=U$ and $V$ is a product of $\ell-1\ge2$ nontrivial zero-sum sequences, a contradiction to $V\in\A(G)$.
Similarly, $W_i\nmid V$, whence $\ell\le\min\{|U|,|V|\}$.
Thus $0\nmid S$ and, by Lemma~\ref{lem:known},
\begin{equation}\label{eq:size}
 m<k\le\min\{|U|,|V|\}\le\max\{|U|,|V|\}\le2m-1.
\end{equation}
In particular, $|S|\le4m-2$ and $g^{\ord(g)}$ divides neither $U$ nor $V$ for any $g\in G$.
Since $k$ depends only on $S$, \eqref{eq:size} holds for every factorization $S=UV$ of length two.

For $G=C_4^3$ and $k=8$, Part~1 of the following lemma was proved in \cite[Lemma~4.3]{Ge-Li-Ya26a}.
For $C_m\oplus C_n$ with $2\le m\mid n$ and $m<n$, the interchange of subsequences in Part~2 was used in \cite[Lemma~3.1 and (3.3)]{Ya26}.

\begin{lemma}\label{lem:exchange}
\begin{enumerate}
\item For every $\emptyset\ne J\subsetneq[1,k]$ we have $\min\Lset(W_J)=|J|$.
\item If $A\mid U$, $B\mid V$, $\sigma(A)=\sigma(B)$ and $|A|+|B|<k$, then $(UA^{-1})B$ and $(VB^{-1})A$ are minimal zero-sum sequences and neither is divisible by any $W_i$.
If $x\mid U$ and $x\mid -V$, then $\vg_x(E)\le\ord(x)$, and no zero-sum $T\mid E$ with $|T|<k$ satisfies $0<\vg_x(T)<\vg_x(E)$.
\end{enumerate}
\end{lemma}
\begin{proof}
1. Assume to the contrary that $\min\Lset(W_J)<|J|$.
Together with the factors $W_i$ with $i\notin J$, a factorization of $W_J$ of minimal length yields a factorization of $S$ of length less than $k$, whence of length two by \eqref{eq:main}.
But for $i\notin J$, $SW_i^{-1}$ is a product of $k-1\ge2$ minimal zero-sum sequences, a contradiction.

2. Let $A\mid U$ and $B\mid V$ with $\sigma(A)=\sigma(B)$ and $|A|+|B|<k$.
We first show that $U'=(UA^{-1})B$ and $V'=(VB^{-1})A$ are minimal zero-sum sequences.
If $A=1$ or $B=1$, then $A=B=1$ by \eqref{eq:size} and the minimality of $U$ and $V$.
Suppose that $A,B\ne1$.
Since $UA^{-1}$ and $VB^{-1}$ are zero-sum free, every minimal zero-sum sequence dividing $U'$ contains a term of $B$ and every one dividing $V'$ contains a term of $A$.
Thus any two factorizations of $U'$ and $V'$ yield a factorization of $S$ of length at most $|A|+|B|<k$, whence $U',V'\in\A(G)$ by \eqref{eq:main}.
In either case $W_i$ divides neither $U'$ nor $V'$, since otherwise $SW_i^{-1}\in\A(G)$, a contradiction.

Let $x\mid U$ and $-x\mid V$, and assume to the contrary that there is a zero-sum subsequence $T\mid E$ with $|T|<k$ and $0<\vg_x(T)<\vg_x(E)$.
Since $x\mid T$ and $x\mid ET^{-1}$, there are $A\mid U$ and $B\mid V$ such that $T=A(-B)$, $x\mid A$, and $-x\mid VB^{-1}$.
Then $\sigma(A)=\sigma(B)$, whence $(VB^{-1})A\in\A(G)$.
But $x(-x)\mid (VB^{-1})A$ and $|(VB^{-1})A|\ge k>2$ by \eqref{eq:size}, a contradiction.
In particular, $\vg_x(E)\le\ord(x)$, since otherwise $T=x^{\ord(x)}$ would be such a subsequence.
\end{proof}

For a factorization $S=UV$ with $|V|$ maximal we associate with each nontrivial zero-sum subsequence of $U\gcd(U,-V)$ of length less than $k$ a distinct element of order two.
Let $G[2]=\{g\in G\colon 2g=0\}$, whence $|G[2]|=\gcd(2,m)^2$.

\begin{lemma}\label{lem:torsion}
Among all factorizations $S=UV$ of length two in \eqref{eq:main}, let $|V|$ be maximal.
Let $u=|U|$, $v=|V|$, $P=\gcd(U,-V)$, and $b\in[m+1,k]$.
\begin{enumerate}
\item There are at most $|G[2]|-1$ nontrivial zero-sum subsequences of $UP$ of length less than $b$, even if subsequences with distinct sets of indices are counted separately.
\item We have
\begin{equation}\label{small:pairs}
 3b-u-v\le |P|\le 2\D(G)-b+|G[2]|-1-u .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
1. Let $T\mid UP$ be a nontrivial zero-sum subsequence with $|T|<b$, and let $X=\gcd(T,U)$ and $Z=TX^{-1}$.
Since $|T|<b\le u$ and $U\in\A(G)$, we have $1\ne Z\mid P$.
For every $g\mid Z$, we have $\vg_g(X)=\vg_g(U)\ge\vg_g(P)\ge\vg_g(Z)$, whence $Z\mid X$.
On the other hand, $-Z\mid V$, $\sigma(X)=\sigma(-Z)$, and $|X|+|Z|<k$.
Thus $V(-Z)^{-1}X\in\A(G)$ by Part~2 of Lemma~\ref{lem:exchange}, and the maximality of $v$ implies that $v-|Z|+|X|\le v$.
Consequently, $X=Z$ and $T=X^2$ with $X\mid P$.
Since $1\ne X\mid U$ and $|X|<|U|$, we obtain $\sigma(X)\in G[2]\setminus\{0\}$.

We assert that, for every $h\in G[2]\setminus\{0\}$, there is at most one such $X$ with $\sigma(X)=h$.
Indeed, if $\sigma(X_1)=\sigma(X_2)=h$, then $X_1X_2\mid P^2\mid E$, $\sigma(X_1X_2)=0$ and $|X_1X_2|<b$.
For every $g\mid X_1X_2$, Part~2 of Lemma~\ref{lem:exchange} implies that $2\vg_g(P)\ge\vg_g(X_1)+\vg_g(X_2)=\vg_g(E)\ge2\vg_g(P)$.
Thus $\vg_g(X_1)=\vg_g(X_2)=\vg_g(P)$ for every $g\mid X_1X_2$, whence $X_1=X_2$.
Moreover, since $X=Z$, we have $\vg_g(X)=\vg_g(U)=\vg_g(P)$ for every $g\mid X$.
Hence $\vg_g(T)=\vg_g(UP)$ for every $g\mid T$, and the set of indices of $T$ in $UP$ is uniquely determined by $X$.

2. Since every $W_i$ of length two is of the form $g(-g)$ with $g\mid U$ and $-g\mid V$, there are at most $|P|$ such factors.
Thus $u+v\ge3k-|P|\ge3b-|P|$.
By Part~1 there exists a subsequence $T\mid UP$ of length at most $|G[2]|-1$ such that $(UP)T^{-1}$ has no nontrivial zero-sum subsequence of length less than $b$.
Indeed, it suffices to include in $T$ one term from each of the subsequences in Part~1, counting each index only once.
Since $m\le b-1<\D(G)$, Lemma~\ref{lem:shortbound} implies that
\[
 u+|P|-(|G[2]|-1)\le |(UP)T^{-1}|<\mathsf s_{\le b-1}(G)=2\D(G)-b+1 \,,
\]
and \eqref{small:pairs} follows.
\end{proof}

For $m\ge5$, Baginski, Geroldinger, Grynkiewicz, and Philipp \cite[Proposition~3.4]{Ba-Ge-Gr-Ph13a} proved that $3\notin\Lset(U(-U))$ for every $U\in\A(G)$ with $|U|=2m-1$.
In Part~1 of Theorem~\ref{th:exact} we maximize $\min(\Lset(U(-U))\setminus\{2\})$ over all $U\in\A(G)$.

\begin{proof}[Proof of Theorem~\ref{th:exact}, Part~1]
The examples for odd $m$ and for $m=2d$ show that the maximum is at least $2\lfloor m/2\rfloor+1$.
Assume to the contrary that $k=\min(\Lset(U(-U))\setminus\{2\})\ge 2\lfloor m/2\rfloor+2$ for some $U\in\A(G)$.
By \eqref{eq:size}, $|U|\ge k>m$.
Since each of the $|U|$ pairs in the factorization of $U(-U)$ into pairs contains a term of each factor in any factorization of length two, both factors have length $|U|$.
Let $\mathcal I$ denote the family of all sets of indices of nontrivial zero-sum subsequences of $U^2$ of length less than $k$.
By Part~1 of Lemma~\ref{lem:torsion}, with $V=-U$, $P=U$, and $b=k$, we have $|\mathcal I|\le\gcd(2,m)^2-1$.

We first show that there exists a set $J\subseteq[1,2|U|]$ with $1\le |J|\le k-m+1$ such that $J\cap I\ne\emptyset$ and $J\not\subseteq I$ for all $I\in\mathcal I$.
If $\mathcal I=\emptyset$, we may take $J=\{1\}$.
Otherwise $m$ is even, whence $k-m+1\ge3$ and $\mathcal I=\{I_1,I_2,I_3\}$, where $I_1,I_2,I_3$ need not be distinct.
If $I_1,I_2,I_3$ are pairwise disjoint, it suffices to take one index from each of them.
Otherwise, after relabeling if necessary, there exists a $j\in I_1\cap I_2$.
Since $|I_1\cup I_2|\le2k-2<2|U|$, there exists $j'\in[1,2|U|]\setminus(I_1\cup I_2)$.
Then $\{j,j'\}$ has the required properties for $I_1$ and $I_2$, and by adjoining at most one further index we obtain a set $J$ with the required properties for all three sets.

We now use the argument of Fan, Gao, Wang, Zhong, and Zhuang \cite[proof of Theorem~2, Part~1]{Fa-Ga-Wa-Zh-Zh12a}.
Let $R$ be the subsequence of $U^2$ formed by the terms with indices in $[1,2|U|]\setminus J$.
Since $J\cap I\ne\emptyset$ for all $I\in\mathcal I$, $R$ has no nontrivial zero-sum subsequence of length at most $m$.
Thus, by Lemma~\ref{lem:shortbound},
\[
 2m-1\le 2k-(k-m+1)\le |R|<\mathsf s_{\le m}(G)=3m-2.
\]
Let $a=3m-2-|R|\in[1,m-1]$.
By Lemma~\ref{lem:multiple} there exists a zero-sum subsequence $T\mid R0^a$ with $|T|\in\{m,2m\}$.
If $|T|=m$, then, since $a<m$, $R$ has a nontrivial zero-sum subsequence of length at most $m$, a contradiction.
Thus $|T|=2m$ and $U^2 0^a T^{-1}$ is a zero-sum sequence of length $|J|+m-2\le k-1$.
Omitting the zeros, we obtain a zero-sum subsequence of $U^2$ whose set of indices belongs to $\mathcal I$ and contains $J$, a contradiction.
\end{proof}

For $m=2,3$ the next proposition follows from \cite[Corollary~5.1, Part~2]{Ge-Gr-Sc11a} and Lemma~\ref{lem:catenary}.
For $m=4$, Geroldinger and Zhong \cite[Lemma~3.3]{Ge-Zh15a} proved that $\daleth(C_4^2)=\mathsf c(C_4^2)=5$.

\begin{proposition}\label{small:exact}
For $2\le m\le10$ we have $\daleth(C_m^2)=2\lfloor m/2\rfloor+1$.
\end{proposition}
\begin{proof}
By Part~1 of Theorem~\ref{th:exact}, it remains to show that $\daleth(G)<b$, where $b=2\lfloor m/2\rfloor+2$.
Assume to the contrary that \eqref{eq:main} holds with $k\ge b$.
Then $m\ne2$ by \eqref{eq:size}.
For $m\in[3,10]$ the proof is completed by a finite calculation, for which we first derive two necessary conditions.

Among all factorizations $S=UV$ of length two, let $|V|$ be maximal and let $u=|U|$, $v=|V|$, $P=\gcd(U,-V)$, and $E=U(-V)$.
Then $b\le u\le v\le2m-1$ by \eqref{eq:size}, and $|P|$ satisfies \eqref{small:pairs} by Part~2 of Lemma~\ref{lem:torsion}.
Let $1\ne X\mid U$ and $1\ne Y\mid V$, and let $x=|X|$ and $y=|Y|$.
We assert that
\begin{align}
 \sigma(X)=\sigma(Y),\quad x+y<b
   &\ \Longrightarrow\ 0\le y-x\le v-u,\label{small:equal}\\
 \sigma(X)=-\sigma(Y),\quad x+y<u
   &\ \Longrightarrow\ x-y\le u-b,\quad y-x\le v-b.\label{small:opposite}
\end{align}
Indeed, if $\sigma(X)=\sigma(Y)$ and $x+y<b$, then $UX^{-1}Y$ and $VY^{-1}X$ are minimal zero-sum sequences by Part~2 of Lemma~\ref{lem:exchange}.
Thus $u-x+y\le v$ and $v-y+x\le v$ by the maximality of $v$, whence \eqref{small:equal} follows.
Suppose that $\sigma(X)=-\sigma(Y)$ and $x+y<u$.
Then $XY$ and $S(XY)^{-1}$ are zero-sum sequences and $|S(XY)^{-1}|>v$.
Thus they cannot both be minimal zero-sum sequences.
Since $X,Y,UX^{-1}$, and $VY^{-1}$ are zero-sum free, each factor in a factorization of either sequence contains a term of $U$ and a term of $V$.
Consequently,
\[
 b\le k\le\min\{x,y\}+\min\{u-x,v-y\}\le\min\{y+u-x,x+v-y\}\,,
\]
proving \eqref{small:opposite}.

The program and the results of the calculation for each pair $(m,u)$ are included in the supplementary material \texttt{small\_orders\_check.tex}.
The sets $\Sigma_{=j}(A)$ are determined recursively by $\Sigma_{=0}(A)=\{0\}$ and $\Sigma_{=j}(Ag)=\Sigma_{=j}(A)\cup(g+\Sigma_{=j-1}(A))$ for $j\ge1$.
The nonzero elements $(i,j)$ of $G$, where $0\le i,j<m$, are ordered by $mi+j$, and the terms of $U$ and $V$ are taken in nondecreasing order.
Every proper initial segment is required to be zero-sum free, and the last term is the negative of the sum of all the other terms.
These conditions suffice for minimality, since the complement of a proper zero-sum subsequence containing the last term would be a nontrivial zero-sum subsequence of the initial segment.
Moreover, each term of $U$ apart from the last is required to be minimal in its orbit under the automorphisms of $G$ fixing all the preceding terms.
Indeed, if a smaller term were possible, then, after reordering, we would obtain a lexicographically smaller sequence.
Thus the lexicographically smallest sequence in each orbit of $U$ is considered, and no such restriction is imposed on $V$.

For each $U$ and each $v\in[u,2m-1]$, the sums of subsequences of $V$ excluded by \eqref{small:equal} and \eqref{small:opposite} are determined by means of $-\Sigma_{=x}(U)=\Sigma_{=u-x}(U)$.
In addition to \eqref{small:pairs}, we have $\vg_g(E)\le\ord(g)$ for every $g\in G\setminus\{0\}$, by Part~2 of Lemma~\ref{lem:exchange} if $g\mid P$, and by the minimality of $U,V$ and $u,v>m$ otherwise.
Finally, if $g\mid P$ and $\ell=\vg_g(E)$, then
\begin{equation}\label{small:last}
 -ig\notin\Sigma_{=j}(Eg^{-\ell})\qquad(1\le i<\ell,\ 0\le j<b-i).
\end{equation}
Otherwise there would be a zero-sum subsequence $T\mid E$ with $|T|<b$ and $\vg_g(T)=i$, a contradiction to Part~2 of Lemma~\ref{lem:exchange}.

Before testing \eqref{small:last}, there are $10$ pairs $(U,V)$ for $(m,u)=(7,8)$, $124$ pairs for $(m,u)=(9,10)$, and none for the other values of $(m,u)$.
These numbers are summed over $v\in[u,2m-1]$ and distinct pairs need not belong to distinct orbits.
None of these pairs satisfies \eqref{small:last}, a contradiction.
\end{proof}

In Section~\ref{sec:plane} we need the following two estimates for the number of subsequence sums.

\begin{lemma}\label{lem:height}
Let $A=A_1\cdot \ldots \cdot A_h$ be a zero-sum free sequence over a finite abelian group, where $h\in\N$ and $A_1,\ldots,A_h$ are nontrivial.
Then $|\Sigma(A)|\ge\sum_{i=1}^h|\Sigma(A_i)|$ by \cite[Lemma~2.1]{Ga-Li-Pe-Su08a}.
For every $i\in[1,h]$ such that the terms of $A_i$ are distinct, we have $|\Sigma(A_i)|\ge |A_i|^2/6$ by \cite[Theorem~1.1]{Ga-Hu-Hu-Li-Li-Pe20a}.
\end{lemma}

Following Lev \cite[Lemma~7, (1) of the preprint arXiv:2212.10377]{Le24a}, let $h=\hgt(A)$ and $A_i=\prod_{\vg_g(A)\ge i}g$ for $i\in[1,h]$.
Then $A=A_1\cdot \ldots \cdot A_h$ and, by Lemma~\ref{lem:height} and the Cauchy--Schwarz inequality, $|\Sigma^*(A)|>|\Sigma(A)|\ge\frac16\sum_{i=1}^h|A_i|^2\ge|A|^2/(6h)$.

\section{Representatives in the integer plane}\label{sec:plane}

Let $S=UV$ be as in \eqref{eq:main}.
Among all factorizations $S=W_1\cdot \ldots \cdot W_k$ of length $k$, we consider one for which
\begin{equation}\label{eq:order}
 \left(|\{i:|W_i|=2\}|,\ |\{i:|W_i|=3\}|,\ \sum_{i=1}^k\sum_{x\in G}\vg_x(W_i)^2\right)
\end{equation}
is maximal in the lexicographic order.
Let $W_i=X_iY_i$ as in Section~\ref{sec:pre}, where $U=X_1\cdot \ldots \cdot X_k$ and $V=Y_1\cdot \ldots \cdot Y_k$.
With respect to a basis of $G$, let $\widetilde x$ denote the representative of $x\in G$ in $(-m/2,m/2]^2$ and let $\|x\|_m=\|\widetilde x\|_1$, where $\|(a,b)\|_1=|a|+|b|$.

\begin{theorem}\label{th:main}
There is an absolute constant $K$ with the following property.
Let $m$ be sufficiently large and suppose that \eqref{eq:order} is maximal in the lexicographic order.
Then there are an endomorphism $\varphi$ of $G$ and a subset $I\subseteq[1,k]$ with $|\ker\varphi|,|I|\le K$ such that
\begin{equation}\label{eq:plane}
 \sum_{x\mid W_i}\|\varphi(x)\|_m\le K|W_i|,\qquad
 \sum_{x\mid W_i}\widetilde{\varphi(x)}=0\quad\text{in }\Z^2\qquad(i\notin I),
\end{equation}
where in both sums the terms of $W_i$ are counted with their multiplicities.
\end{theorem}

The proof of Theorem~\ref{th:main} depends on the multiplicity of a factor $T$ of length at most four and on the factorizations of the powers of $T$.

\begin{lemma}\label{th:short}
Let $m$ be sufficiently large and suppose that \eqref{eq:order} is maximal in the lexicographic order.
Then there is a $T\in\A(G)$ with $|T|\le4$ and $n(T)\ge cm$, where $c>0$ is an absolute constant.
Moreover, $T^r$ has a unique factorization for all $r\in[1,n(T)]$ with $r<k$.
\end{lemma}
\begin{proof}
Let $d\in[2,4]$ and let $s\ge3$ and $h\ge1$ be integers with $sh<k$ and $(h+1)^s>m^2$.
We assert that there are at most $c_0s^{c_0}$ distinct $W\in\A(G)$ with $|W|=d$ and $n(W)\ge h$, where $c_0$ is an absolute constant.
For each such $W=w_1\cdot \ldots \cdot w_d$ let $w=(w_1,\ldots,w_d)$, and for $a\in\mathcal P=\{a\in\N_0^d\colon\sum_j a_j\le6\}$ let $aw=\sum_j a_jw_j$.

Assume to the contrary that there are more than $c_0s^{c_0}$ such tuples, and let $B$ be a sufficiently large absolute constant.
Whenever $aw$ is not constant for some $a\in\mathcal P$ and assumes a value $g\in G$ on at least a proportion $1/(Bs^6)$ of the tuples, we restrict ourselves to the tuples with $aw=g$.
This can be done at most $|\mathcal P|$ times, whence at least $c_0s^{c_0}/(Bs^6)^{|\mathcal P|}>2s$ tuples remain for $c_0$ sufficiently large in terms of $B$.
Let $D$ be the subspace of $\Q^d$ spanned by all $a\in\mathcal P$ for which $aw$ is constant on the remaining tuples.
If $a\in\mathcal P\cap D$, then $qa$ is an integral linear combination of these vectors for some bounded $q\in\N$, since $\mathcal P$ is finite.
Thus $q(aw)$ is constant and $aw$ assumes at most $q^2$ values, since $|\{g\in G\colon qg=0\}|\le q^2$.
By the choice of $B$ and of the remaining tuples, $aw$ is constant.
In particular, $D\ne\Q^d$, since otherwise all the tuples would coincide.

We show that there are $s$ distinct tuples $w^{(1)},\ldots,w^{(s)}$ such that $\sum_i a_iw^{(i)}=0$ with $a_i\in\mathcal P$ and $\sum_{i,j}a_{ij}\le6$ implies $a_i\in D$ for all $i\in[1,s]$.
Suppose that $w^{(1)},\ldots,w^{(j-1)}$ have already been chosen.
For each $a\in\mathcal P\setminus D$ we exclude all $w$ for which $-aw$ is a sum of at most six terms, each of which is an entry of an earlier tuple or a constant value corresponding to some $a'\in\mathcal P\cap D$, with repetitions allowed.
There are at most $|\mathcal P|(ds+|\mathcal P|+1)^6<Bs^6/2$ such conditions.
Each excludes fewer than a proportion $1/(Bs^6)$ of the tuples, whence there is a $w^{(j)}$ distinct from the preceding tuples.
If $a_i\notin D$ for some $i$ in the above relation and $j$ is maximal with this property, then all $a_iw^{(i)}$ with $i>j$ are constant values, a contradiction to the choice of $w^{(j)}$.

Since finitely many proper subspaces do not cover $D^\perp$ over $\Q$, there is a $\lambda\in D^\perp$ with $\sum_j a_j\lambda_j\ne0$ for every $a\in\mathcal P\setminus D$.
We have $(1,\ldots,1)\in D$ and hence $\sum_j\lambda_j=0$.
For $i\in[1,s]$, let $A_i$ consist of the terms of $w^{(i)}$ with $\lambda_j>0$ and $B_i$ of those with $\lambda_j\le0$.
Then $A_i,B_i\ne1$.
Since $(h+1)^s>|G|$, two of the sums $\sum_i b_i\sigma(A_i)$ with $b_i\in[0,h]$ coincide.
Thus $\sum_i z_i\sigma(A_i)=0$ for some $z_i\in[-h,h]$ with $1\le r=\sum_i|z_i|\le sh<k$.
In particular, $\prod_{z_i>0} A_i^{z_i}\prod_{z_i<0}B_i^{-z_i}$ and its complement in $\prod_i(A_i B_i)^{|z_i|}$ are zero-sum sequences.

We assert that every minimal zero-sum sequence of length at most six dividing either of these two sequences consists of terms with $\lambda_j=0$.
Indeed, denoting by $a_{ij}$ the number of times the $j$-th term of $w^{(i)}$ is used, we have $a_i=(a_{i1},\ldots,a_{id})\in D$ by the choice of the tuples.
Thus $\sum_j a_{ij}\lambda_j=0$, and for each $i$ only terms of $A_i$ or only terms of $B_i$ are used, whence the assertion.
There are at most $d-2$ indices $j$ with $\lambda_j=0$, and for each such $j$ the $j$-th entry is constant, since the $j$-th unit vector belongs to $D$.
No two of these entries are opposite by the minimality of the original factors.
Moreover, none has order two, since it would divide $UV$ with multiplicity at least $s\ge3$ and hence $U$ or $V$ with multiplicity at least two.
If in factorizations of the two sequences the factors of length at most six have total length $a$, then $a\le(d-2)r\le2r$.
Thus the total number of factors is at most $a/3+(dr-a)/7\le2r/3+2r/7<r$, a contradiction to Lemma~\ref{lem:exchange}.

For $h=1$ and $s=\lfloor2\log_2 m\rfloor+1$ we obtain $O((1+\log m)^{c_0})$ distinct factors of length at most four.
Hence there are only $o(m)$ indices $i$ with $|W_i|\le4$ and $n(W_i)<\lfloor m^{2/3}\rfloor$.
For $h=\lfloor m^{2/3}\rfloor$ and $s=3$ the number of distinct factors of length at most four and multiplicity at least $h$ is bounded.
If $j$ is the number of indices $i$ with $|W_i|\le4$, then $2j+5(k-j)\le|S|<4m$.
Thus $j>m/3$, whence $n(T)\ge cm$ for some such $T$ and some absolute constant $c>0$.

It remains to prove that $T^r$ has a unique factorization.
By \eqref{eq:size} and the minimality of $U,V$, we have $\ord(u)\ge n(T)/2$ for every $u\in\supp(T)$.
Thus, if $|T|\ge3$, no pair divides $T^r$.
Suppose that $|T|=4$ and that a triple divides $T^r$.
By the minimality of $T$ and the orders of its terms, the triple is of the form $u^2v$ with $u\ne v$, and hence divides $T^2$.
Its complement in $T^2$ is a minimal zero-sum sequence since it has length five and is not divisible by a pair.
Replacing the two factors $T$ by these two sequences increases the number of triples without changing the number of pairs, a contradiction to \eqref{eq:order}.
Thus every factor of $T^r$ has length at least $|T|$ and, by Lemma~\ref{lem:exchange}, every factorization of $T^r$ has length $r$.
Let $T^r=T_1\cdot \ldots \cdot T_r$ with $T_i\in\A(G)$.
Then $|T_i|=|T|$ for all $i\in[1,r]$, whence the numbers of pairs and triples are unchanged.
Since $\sum_i\vg_g(T_i)=r\vg_g(T)$ for every $g\in G$, it follows from \eqref{eq:order} that
\[
 0\ge\sum_{i=1}^r\sum_{g\in G}\big(\vg_g(T_i)^2-\vg_g(T)^2\big)
 =\sum_{i=1}^r\sum_{g\in G}\big(\vg_g(T_i)-\vg_g(T)\big)^2.
\]
Thus $T_1=\ldots=T_r=T$.
\end{proof}

Let $T$ be as in Lemma~\ref{th:short} with $0<c<1/10$ and let $m$ be sufficiently large in terms of $c$.
In the next two lemmas we suppose that $T=u^av^b$ with $u\ne v$ and $a,b\in\N$.
Let $x=au=-bv$, $n=\ord(x)$, $d=m/n$ and $\rho=c/10$.
Since $2(\ord(u)-1)\ge a n(T)$ and $2(\ord(v)-1)\ge b n(T)$, we have $n\ge\ord(u)/a\ge cm/2$ and hence $d\le2/c$.

For $J\subseteq[1,k]$, $Z\mid W_J$ and $s\in\Z$ with $|J|,|s|\le\rho m$, we obtain
\begin{equation}\label{eq:horizontal}
 \sigma(Z)=sx\qquad\Longrightarrow\qquad |s|\le |W_J|-|J|.
\end{equation}
Indeed, if $s\ne0$, then, replacing $Z$ by $W_JZ^{-1}$ if necessary, we may assume that $s>0$.
Since $n(T)-|J|\ge s$, there are $s$ factors $T$ with indices not in $J$.
Then $Zv^{bs}$ and $(W_J Z^{-1})u^{as}$ have sum zero, and every factor of either sequence contains a term of $W_J$, since $as<\ord(u)$ and $bs<\ord(v)$.
Thus $|J|+s\le|W_J|$ by Lemma~\ref{lem:exchange}, since $|J|+s<k$.

\begin{lemma}\label{lem:line}
Let $L\ge4$ and $q\ge1$ be integers, and let $\langle u,v\rangle\le H\le G$ with $[H:\langle x\rangle]\le q$.
If $m$ is sufficiently large in terms of $c,L,q$, then
\[
 \sum_{\substack{i\in[1,k]\\ |W_i|\le L}} |(W_i)_H|\le(1+c/4)m .
\]
\end{lemma}
\begin{proof}
We first show that the number of distinct terms in the sequences $(W_i)_H$ with $|W_i|\le L$ is bounded in terms of $c,L,q$.
For each coset of $\langle x\rangle$ in $H$ let $z$ be a representative, whence the elements of this coset are of the form $z+tx$ with $t\in[0,n-1]$.
Partitioning $[0,n-1]$ into a bounded number of intervals of diameter at most $\rho m$, we obtain a partition of $H$ into $l$ subsets, where $l$ is bounded in terms of $c,q$.
If $w\mid W_i$ and $w'\mid W_j$ belong to the same part, $i\ne j$ and $|W_i|,|W_j|\le L$, then $w-w'=s x$ with $|s|\le\rho m$.
By \eqref{eq:horizontal} with $J=\{i,j\}$ and $Z=w(W_j(w')^{-1})$, we have $|s|\le2L-2$.
Thus, for each subset containing such a $w$, all terms in this subset belonging to factors $W_j$ with $j\ne i$ and $|W_j|\le L$ lie in $\{w+sx\colon |s|\le2L-2\}$, and $W_i$ has at most $L$ terms.

Since $\vg_u(S)\ge an(T)$, we may assume that $\vg_u(U)\ge a$, interchanging $U,V$ and $X_i,Y_i$ if necessary.
Such an interchange replaces $E$ by $-E$ and does not change the $W_i$.
Then $\vg_v(U)<b$ by the minimality of $U$, whence $\vg_v(V)\ge b$ and $\vg_u(V)<a$, since $n(T)\ge cm$.
Thus, apart from at most $a+b-2$ indices $j$ with $W_j=T$, we have $X_j=u^a$ and $Y_j=v^b$.
If $A\mid U$, $B\mid V$ and $A(-B)$ is a zero-sum sequence of length at most $m$, then $A(-B)$ cannot contain all terms of such an $X_j$ and none of the corresponding $-Y_j$.
Indeed, otherwise $W_j\mid(VB^{-1})A$, a contradiction to Lemma~\ref{lem:exchange}.

Let $F=\prod_{|W_i|\le L}(X_i(-Y_i))_H$.
By the first part of the proof, $|\supp(F)|$ is bounded.
Let $w_1,\ldots,w_f$ be the distinct terms of $F$ with $n_i=\vg_{w_i}(F)\ge\sqrt m$, one of which is $u$.
We assert that for each $i\in[1,f]$ there are bounded positive integers $h_i,s_i$ with $h_iw_i=s_ix$.
Two of $0,w_i,\ldots,lw_i$ belong to the same subset of the partition of $H$, whence $h_iw_i=s_ix$ for some $h_i\in[1,l]$ and $|s_i|\le\rho m$.
Since $n_i\ge\sqrt m>lL$, we may use $h_i$ terms $w_i$ of $F$ belonging to distinct factors of length at most $L$.
If $w_i$ comes from $U$ we use $w_i$ itself, and if it comes from $-V$ we use the complement of $-w_i$ in the corresponding factor.
In both cases the sum is $w_i$, and thus \eqref{eq:horizontal} implies $|s_i|\le lL$.
If $s_i=0$, then $\ord(w_i)\le l$ and $n_i\le2(l-1)$, a contradiction.
Suppose that $s_i<0$.
Apart from the $h_i$ factors containing the prescribed terms $w_i$, there are at least $n(T)-(a+b-2)-h_i\ge |s_i|$ indices $j$ with $X_j=u^a$ and $Y_j=v^b$, since $n(T)\ge cm$ and $h_i,|s_i|$ are bounded.
The $h_i$ terms $w_i$ together with $|s_i|$ such $X_j$ form a zero-sum subsequence of $E$ of bounded length containing none of the corresponding terms of $-Y_j$, a contradiction.
Hence $s_i>0$.

Assume to the contrary that $|F|>(1+c/4)m$.
Let $Q=l!$, $g=\gcd(Qs_1/h_1,\ldots,Qs_f/h_f)$ and $b_i=Qs_i/(gh_i)$, so that $Qw_i=b_i g x$.
Since there are only finitely many possibilities for $(b_1,\ldots,b_f)$ and $\gcd(b_1,\ldots,b_f)=1$, there are bounded integers $c_i$ such that $\sum_i b_ic_i=1$.
Let $M=\sum_i b_in_i$.
Then $M\ge |F|-|\supp(F)|\sqrt m>(1+c/8)m$ and $M=O(m)$.
For each $i$ let $r_i$ be an integer nearest to $m n_i/M$ subject to $r_i\equiv m c_i\bmod Q$.
Since $r_i=mn_i/M+O(1)$, the integer $t=m-\sum_i b_i r_i$ is bounded, and $Q\mid t$ by the choice of the $c_i$.
For $t_i=r_i+tc_i$ we have $\sum_i b_it_i=m$ and $4\le t_i\le n_i-4$, since $m/M$ is bounded away from zero and one and $n_i\ge\sqrt m$.
Since $\sum_i b_i(t_i-mc_i)=m-m\sum_i b_ic_i=0$ in $\Z$, $Q\mid t_i-mc_i$ for every $i$ and $mG=\{0\}$, we obtain
\[
 \sum_i t_i w_i=\sum_i(t_i-mc_i)w_i
 =\sum_i\frac{t_i-mc_i}{Q}\,b_i g x=0 .
\]
For some $j$ with $X_j=u^a$ and $Y_j=v^b$, we may include all positions of $X_j$ and none of $-Y_j$ in $\prod_i w_i^{t_i}\mid F$.
Indeed, $a+b\le4$ and $4\le t_i\le n_i-4$, whence this is possible even if $u=-v$.
But $\sum_i t_i\le\sum_i b_it_i=m$, a contradiction to Lemma~\ref{lem:exchange}.
\end{proof}

\begin{lemma}\label{lem:many}
There are constants $L\ge4$ and $\lambda>0$, depending only on $c$, an element $y\in G$ and a homomorphism $\psi\colon G\to C_m$ with $\psi(u)=\psi(v)=0$ such that for at least $\lambda m$ indices $i$ we have
\[
 |W_i|\le L,\qquad W_i=P_i Q_i,\qquad \sigma(P_i)=-\sigma(Q_i)=y .
\]
Moreover, the representatives of the terms of $\psi(P_i)$ lie in $(0,m/(2L+1)]$ and those of $\psi(Q_i)$ in $[-m/(2L+1),0)$.
\end{lemma}
\begin{proof}
Let $\pi\colon G\to C_m$ be the homomorphism defined by $\pi(w)=\det(x,w)$ with respect to the chosen basis of $G$.
Since the greatest common divisor of the entries of $x$ and $m$ is $d$, we have $|\pi(G)|=m/d$ and $[\ker\pi:\langle x\rangle]=d^2$.
Let $L>8/c$, $h=2L+1$ and $r>2Lh^L$ be integers and let $H=\ker(6r!\pi)$.
Since $a,b\in[1,3]$ and $au=-bv=x$, we have $6\pi(u)=6\pi(v)=0$.
Thus $\langle u,v\rangle\le H$ and $[H:\langle x\rangle]\le6r!d^2$.
Let $s$ denote the number of indices $i$ with $|W_i|\le L$ and $(W_i)_H=1$.
Since fewer than $4m/L$ factors have length greater than $L$ and $|T_H|=|T|\ge2$, Lemma~\ref{lem:line} implies that $k-4m/L-s+n(T)\le(1+c/4)m$.
Hence $s\ge cm/4$.

For each of these $s$ factors $W_i$, we consider the $m$ tuples of representatives of the terms of $(6\alpha\pi)(W_i)$ in $[0,m)^{|W_i|}$, where $\alpha\in[0,m-1]$.
One of the $h^{|W_i|}$ boxes of side $m/h$ contains the tuples corresponding to at least $m/h^L$ values of $\alpha$.
Subtracting one of these values from all of them modulo $m$, we obtain at least $m/h^L$ values of $\alpha$ for which the representatives in $(-m/2,m/2]$ have absolute value at most $m/h$.
If $w\mid W_i$, then $w\notin H$ and hence $\ord(6\pi(w))>r$.
Hence there are at most $Lm/r<m/(2h^L)$ values of $\alpha$ with $6\alpha\pi(w)=0$ for some $w\mid W_i$.
Counting the pairs $(i,\alpha)$, we obtain a homomorphism $\psi=6\alpha\pi$ such that for at least $cm/(8h^L)$ indices $i$ all representatives of the terms of $\psi(W_i)$ have absolute value in $(0,m/h]$.
Let $\mathcal J$ denote the set of these indices.
For $i\in\mathcal J$ the representatives sum to zero in $\Z$ since $|W_i|m/h<m$.
Let $W_i=P_iQ_i$, where $P_i$ consists of the terms with positive representatives under $\psi$, and let $y_i=\sigma(P_i)=-\sigma(Q_i)$.

We assert that $\sum_{i\in J}y_i\ne tx$ for every $\emptyset\ne J\subseteq\mathcal J$ and every $t\in\Z$ with $|t|\le\rho m$.
Assume to the contrary that equality holds.
Then for $t\ge0$ the two sequences $v^{bt}\prod_{i\in J} P_i$ and $u^{at}\prod_{i\in J}Q_i$ have sum zero.
For $t<0$ we interchange $u^a,v^b$ and replace $t$ by $|t|$.
In either case, $|J|+|t|<k$ since $W_i\ne T$ for $i\in\mathcal J$ and $n(T)>|t|$.
Neither sequence has a nonempty zero-sum subsequence of length at most $L$.
Indeed, in each sequence the nonzero representatives under $\psi$ have the same sign and absolute value at most $m/h$, whereas $\ord(u),\ord(v)>L$.
Thus the two sequences have together at most $(L|J|+4|t|)/(L+1)<|J|+|t|$ factors, a contradiction to Lemma~\ref{lem:exchange}.

We next consider the sequence $\prod_{i\in\mathcal J}(y_i+\langle x\rangle)$ over $G/\langle x\rangle$.
Let $[0,n-1]$ be partitioned into $l=O_c(1)$ intervals of diameter at most $\rho m$.
If the sequence had $l$ disjoint nonempty zero-sum subsequences, the corresponding subsequences over $G$ would have sums $t_1x,\ldots,t_lx$.
Two of the $l+1$ partial sums of the $t_j$ modulo $n$, including zero, would lie in the same interval, a contradiction to our assertion.
Hence, after removing a maximal family of disjoint minimal zero-sum subsequences, either one of them or the remaining zero-sum free sequence has length at least $|\mathcal J|/l$.
Omitting one term in the former case, we obtain a zero-sum free sequence $A$ over $G/\langle x\rangle$ of length at least $\gamma m$ for some $\gamma>0$ depending only on $c$.
Since $|\Sigma^*(A)|\le |G/\langle x\rangle|=dm$, the estimate $|\Sigma^*(A)|>|A|^2/(6\hgt(A))$ following Lemma~\ref{lem:height} yields $\hgt(A)>\gamma^2m/(6d)$.
Thus more than $\gamma^2m/(6d)$ of the $y_i$ belong to one coset of $\langle x\rangle$.

It remains to bound the number of distinct $y_i$ in this coset.
Let $z$ be a representative of the coset and $y_i=z+t_ix$ with $t_i\in[0,n-1]$.
If $i\ne j$ and $t_i,t_j$ belong to the same interval, then $|t_i-t_j|\le2L-2$ by \eqref{eq:horizontal} with $Z=P_iQ_j$.
Thus there are at most $l(2L-1)$ distinct $y_i$ in this coset, and the assertion follows.
\end{proof}

For the proof of Theorem~\ref{th:main} we need the following lemma, which will also be used in Section~\ref{sec:axes} in the case where $(g_1,g_2)$ is a basis of $G$.

\begin{lemma}\label{lem:convert}
Let $S=UV=W_1\cdot \ldots \cdot W_k$ be as in \eqref{eq:main}, $B,\delta>0$ and $t=\lfloor\delta m\rfloor$.
Suppose that there are $g_1,g_2\in G$ such that for every $J\subseteq[1,k]$ with $|J|\le t$, every $Z\mid W_J$ and all $z_1,z_2\in\Z$ we have
\begin{equation}\label{eq:bound}
 \sigma(Z)=z_1g_1+z_2g_2,\quad |z_1|,|z_2|\le t
 \quad\Longrightarrow\quad
 \max\{|z_1|,|z_2|\}\le B(|W_J|-|J|).
\end{equation}
If $m$ is sufficiently large in terms of $B,\delta$, then there are $\varphi,I$ as in Theorem~\ref{th:main} with $K$ depending only on $B,\delta$.
If $(g_1,g_2)$ is a basis, then with respect to this basis we may assume that $\varphi=q\,\mathrm{id}_G$ for some $q\in\N$ depending only on $B,\delta$.
\end{lemma}
\begin{proof}
Let $\theta\colon G\to G$ be the endomorphism defined by $\theta(a,b)=ag_1+bg_2$ and let $H=\theta(G)$.
By \eqref{eq:bound} with $J=\emptyset$ the $(t+1)^2$ elements $\theta(a,b)$ with $0\le a,b\le t$ are distinct, whence $d=|\ker\theta|=[G:H]\le1/\delta^2$.
Since $dG\subseteq H$, for every $x\in G$ there is a $y\in G$ such that $\theta(y)=dx$.
Then $\Psi(x)=dy$ is independent of the choice of $y$ since $d\ker\theta=\{0\}$.
Thus $\Psi$ is an endomorphism of $G$ with $\theta\Psi=\Psi\theta=d^2\,\mathrm{id}_G$.

We partition $G$ into at most $b$ subsets such that the difference of any two elements of the same subset is of the form $\theta(z_1,z_2)$ with $|z_1|,|z_2|\le t$.
Indeed, in each coset $z+H$ let $x-z=\theta(a_1,a_2)$ with $a_1,a_2\in[0,m-1]$ for each $x\in z+H$.
Partitioning $[0,m-1]$ into $\lceil m/(t+1)\rceil$ intervals of cardinality at most $t+1$, we group the $x$ in each coset according to the intervals containing $a_1$ and $a_2$.
Since $d\lceil m/(t+1)\rceil^2$ is bounded in terms of $\delta$, we may take $2\le b\le t$ depending only on $\delta$.

After relabeling, we may suppose that $|W_1|\le\ldots\le|W_k|$.
For each subset of the partition we mark the first $b$ indices $i$ for which $\Sigma^*(W_i)$ intersects this subset, or all such indices if there are fewer than $b$.
Let $i$ be an unmarked index, $l=|W_i|$ and $x\in\Sigma^*(W_i)$.
Then there are $b$ distinct indices $i_j<i$ and $x_j\in\Sigma^*(W_{i_j})$ in the same subset as $x$.
Since $-x_j\in\Sigma^*(W_{i_j})$ by complementation, \eqref{eq:bound} with $J=\{i,i_j\}$ and $\Psi\theta=d^2\,\mathrm{id}_G$ imply $\|\Psi(x-x_j)\|_m\le4Bd^2l$.
Two of the $b+1$ partial sums of $x_1,\ldots,x_b$, including zero, belong to the same subset.
Their difference is a sum of $a$ consecutive terms, say $x_{j+1}+\ldots+x_{j+a}$ with $a\in[1,b]$.
Thus, by \eqref{eq:bound} with $J=\{i_{j+1},\ldots,i_{j+a}\}$, we have
\[
 \|\Psi(ax)\|_m\le \|\Psi(x_{j+1}+\ldots+x_{j+a})\|_m
 +\sum_{\nu=j+1}^{j+a}\|\Psi(x-x_\nu)\|_m
 \le 2Bd^2al+4Bd^2al .
\]
Hence, for $\varphi=b!\,\Psi$ and $c_1=6Bd^2b!$, we obtain $\|\varphi(x)\|_m\le c_1 l$ since $a\mid b!$.
Moreover, $\theta\varphi=d^2b!\,\mathrm{id}_G$, whence $|\ker\varphi|\le(d^2b!)^2$.

Let $I$ consist of the marked indices and all indices $i$ with $|W_i|\ge m/(3c_1)$.
Then $|I|\le b^2+12c_1$ since $|S|<4m$.
We show that, for $i\notin I$, the positive entries in each coordinate of the vectors $\widetilde{\varphi(x)}$ with $x\mid W_i$ sum to at most $c_1|W_i|$.
Otherwise the first partial sum exceeding $c_1|W_i|$ would be at most $2c_1|W_i|<m-c_1|W_i|$, a contradiction to $\|\varphi(x)\|_m\le c_1|W_i|$ for all $x\in\Sigma^*(W_i)$.
The same holds for the absolute values of the negative entries.
Since $\sigma(W_i)=0$, the sum in each coordinate is divisible by $m$ and hence zero.
Thus $\sum_{x\mid W_i}\|\varphi(x)\|_m\le4c_1|W_i|$, proving \eqref{eq:plane}.
If $(g_1,g_2)$ is a basis, then with respect to this basis we have $\theta=\Psi=\mathrm{id}_G$, whence $q=b!$ has the required property.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let $T$ and $c$ be as in Lemma~\ref{th:short}.
Since $\ord(u)\ge n(T)/2$ for every $u\mid T$ and $|T|\le4$, we have $|\supp(T)|\ge2$.
If $|\supp(T)|=2$, let $T=u^av^b$, $g_1=x=au=-bv$ and let $g_2=y$, $L$ and $\lambda$ be as in Lemma~\ref{lem:many}.
If $|\supp(T)|\ge3$, let $T=T_1T_2T_3$ with pairwise disjoint nonempty supports and let $g_i=\sigma(T_i)$ for $i\in[1,2]$, $L=4$ and $\lambda=c$.
By Lemma~\ref{lem:convert} it suffices to prove \eqref{eq:bound} for these $g_1,g_2$ with $B=L+1$, $0<\delta<\min\{c,\lambda,1/10\}/8$ and $t=\lfloor\delta m\rfloor$.
Let $J\subseteq[1,k]$ with $|J|\le t$, $Z\mid W_J$ and $z_1,z_2\in[-t,t]$ with $\sigma(Z)=z_1g_1+z_2g_2$.
We may assume that $(z_1,z_2)\ne(0,0)$.
In both cases we shall find a product $D$ of $r$ factors of length at most $L$ with indices not in $J$ and a subsequence $A\mid D$ such that
\[
 \max\{|z_1|,|z_2|\}\le r\le2t \quad\text{and}\quad
 \sigma(A)=z_1g_1+z_2g_2=\sigma(Z),
\]
and neither $A$ nor $DA^{-1}$ has a nonempty zero-sum subsequence of length at most $L$.

Suppose first that $|\supp(T)|\ge3$.
With $z_3=0$, $b=\min_i z_i$ and $r=\max_i z_i-b$ let $D=T^r$ and $A=\prod_{i=1}^3 T_i^{z_i-b}$.
Then $\sigma(A)=z_1g_1+z_2g_2$ and neither $A$ nor $DA^{-1}$ contains all distinct terms of $T$.
Thus both are zero-sum free, since otherwise $T^r$ would have a factorization with a factor distinct from $T$, a contradiction to Lemma~\ref{th:short}.

It remains to consider the case $|\supp(T)|=2$.
Let $D$ be the product of $|z_1|$ factors $T$ and $|z_2|$ factors $P_iQ_i$ as in Lemma~\ref{lem:many}.
Let $A$ consist of $u^a$ or $v^b$ from each $T$ according as $z_1>0$ or $z_1<0$, and $P_i$ or $Q_i$ from each $P_iQ_i$ according as $z_2>0$ or $z_2<0$.
Then $\sigma(A)=z_1g_1+z_2g_2$.
In each of $A$ and $DA^{-1}$ the nonzero representatives under $\psi$ have the same sign and absolute value at most $m/(2L+1)$.
Since $\ord(u),\ord(v)>L$, neither sequence has a nonempty zero-sum subsequence of length at most $L$.

In either case the required indices exist since $|J|\le t$ and $3t<\min\{cm,\lambda m,k\}$.
Both $Z(DA^{-1})$ and $A(W_JZ^{-1})$ are zero-sum sequences.
By Lemma~\ref{lem:exchange}, their factorizations have together at least $r+|J|$ factors, of which at most $|W_J|$ contain a term of $W_J$.
Hence
\[
 r+|J|\le |W_J|+\frac{|D|}{L+1}\le |W_J|+\frac{Lr}{L+1},
\]
whence $\max\{|z_1|,|z_2|\}\le r\le(L+1)(|W_J|-|J|)$, as asserted.
\end{proof}

\section{Two pairs of large multiplicity}\label{sec:basis}

\begin{theorem}\label{th:basis}
Let $K\ge1$ and suppose that, among all factorizations of $S$ of length $k$, the number of pairs in \eqref{eq:main} is maximal.
Suppose further that \eqref{eq:plane} holds for an endomorphism $\varphi$ of $G$ and a subset $I\subseteq[1,k]$ with $|\ker\varphi|,|I|\le K$.
Then there is a constant $c>0$, depending only on $K$, such that for all sufficiently large $m$ there is a basis $(x,y)$ of $G$ with
\[
 xy\mid U,\qquad (-x)(-y)\mid V,\qquad \min\{n(x(-x)),n(y(-y))\}\ge cm.
\]
\end{theorem}

The endomorphism $\varphi$ in Theorem~\ref{th:main} need not be an automorphism.
We first show how to obtain relations among the terms of $S$ from relations among the vectors $\widetilde{\varphi(g)}$.

Throughout this section, let $m$ tend to infinity along a sequence satisfying the assumptions of Theorem~\ref{th:basis} with the same $K$.
For each $v\in\Z^2$, there are at most $K$ elements $g\in G$ with $v_g=\widetilde{\varphi(g)}=v$.
We number these elements and, if $v\ne0$ and $v_{-g}=-v_g$, we assign the same number to $g$ at $v$ and to $-g$ at $-v$.
For simplicity of notation we denote the pair consisting of $v_g$ and the number of $g$ also by $g$ and call it the \emph{label} of $g$.
We disregard the indices in $I$ and those $i$ for which $W_i$ contains an element of $\ker\varphi$.
Indeed, if $g\in\ker\varphi$, then $\ord(g)\le K$ and $\vg_g(U),\vg_g(V)<\ord(g)$ by \eqref{eq:size}, whence the number of indices thus disregarded is $O_K(1)$.

The sequence of labels of a factor $W_i$ is called its \emph{type}.
By \eqref{eq:plane}, there are only finitely many types of length at most $l$ for every $l\in\N$.
Thus, passing to a subsequence by a diagonal argument, we may assume that $k/m\to\kappa$ and that, for every type $T$, the number of factors of type $T$ divided by $m$ tends to some $q_T$.
Since there are only finitely many ways of assigning the positions of $T$ to $U$ and $V$, we may suppose that the corresponding limits exist for each such assignment.
Let $\mathcal T=\{T\colon q_T>0\}$.
Then $\sum_{g\mid T}v_g=0$ for every $T\in\mathcal T$, and any product of a bounded number of prescribed types from $\mathcal T$ can be formed with distinct indices and fewer than $k$ factors for all sufficiently large $m$.
Since $|S|\le4m-2$, at most $4m/l$ factors have length greater than $l$, whence
\begin{equation}\label{eq:mass}
 \sum_{T\in\mathcal T}q_T=\kappa\ge1,\qquad \sum_{T\in\mathcal T}q_T|T|\le4 .
\end{equation}

Let $\mathcal F\subseteq\mathcal T$ be a finite family and let $g_1,\ldots,g_s$ be the distinct labels in the sequences of $\mathcal F$.
For $a=(a_1,\ldots,a_s)\in\Z^s$ let $\theta(a)=\sum_i a_iv_{g_i}$, $\pi(a)=\sum_i a_ig_i$ and $\Lambda_{\mathcal F}=\tfrac1m\theta(\ker\pi)$.
Since $mG=\{0\}$ and $\theta(a)\equiv\varphi(\pi(a))\pmod{m\Z^2}$, we have $\theta(\Z^s)\subseteq\Lambda_{\mathcal F}\subseteq\Z^2$.
Since $\theta(\Z^s)$ has finite index in the intersection of its real span with $\Z^2$ and this intersection contains $\Lambda_{\mathcal F}$, there are only finitely many possibilities for $\Lambda_{\mathcal F}$.
By a further diagonal argument we may assume that, for every finite $\mathcal F\subseteq\mathcal T$, the lattice $\Lambda_{\mathcal F}$ is independent of $m$ for all sufficiently large $m$ depending on $\mathcal F$.
Since $\Lambda_{\mathcal F}\subseteq\Lambda_{\mathcal F'}$ whenever $\mathcal F\subseteq\mathcal F'$, the union $\Lambda$ of these lattices is a subgroup of $\Z^2$.

\begin{claim}\label{cl:lift}
Let $\mathcal F\subseteq\mathcal T$ be finite, $z\in\Lambda_{\mathcal F}$ and $a\in\Z^s$ with $\theta(a)=mz+O(1)$.
Then there exists an $a^*\in\Z^s$ such that $a_i^*-a_i=O(1)$ for all $i\in[1,s]$, $\theta(a^*)=mz$ and $\pi(a^*)=0$.
\end{claim}
\begin{proof}
For all sufficiently large $m$ depending on $\mathcal F$, we have $mz\in\theta(\ker\pi)$.
Then $\theta(a)-mz\in\theta(\Z^s)$ has only finitely many possible values, each of which has a bounded integral preimage since $\theta$ is independent of $m$.
After subtracting such a preimage from $a$, we have $\theta(a)=mz=\theta(a')$ for some $a'\in\ker\pi$.
Thus $\pi(a)=\pi(a-a')\in\pi(\ker\theta)\subseteq\ker\varphi$.
Reducing the coordinates of $a-a'$ with respect to a basis of $\ker\theta$ modulo $|\ker\varphi|$, we obtain a bounded element of $\ker\theta$ with image $\pi(a)$ under $\pi$.
Subtracting this element from $a$, we obtain $a^*$ as asserted.
\end{proof}

Claim~\ref{cl:lift} holds also for a sublist of the $g_i$ and after replacing some $g_i$ by $-g_i$, provided that $z\in\tfrac1m\theta(\ker\pi)$ for the resulting list.

Let $\R w$ be a line through zero containing a vector $v_g$ with $g\mid T$ for some $T\in\mathcal T$, where $w$ is a generator of the subgroup spanned by all such vectors on this line.
For $v=jw$ let $d(v)=|j|$, and let $c_w$ denote the sum of $q_Td(v_g)$ over all $T\in\mathcal T$ and all positions $g\mid T$ with $v_g\in\R w$.
Since $c_w$ depends only on the line, any nonzero vector on this line can be used as a subscript.

We first show that $c_w\le1$ if both positive and negative multiples of $w$ occur.
Indeed, if two such multiples of opposite signs occur in $U$ with positive limiting multiplicities, then a positive integral relation between them, multiplied by $|\ker\varphi|$, yields a nonempty zero-sum subsequence of $U$ of bounded length, a contradiction.
The same holds for $V$.
Thus, replacing $w$ by $-w$ if necessary, the positive multiples belong to $U$ and the negative multiples to $V$, apart from $o(m)$ positions in each finite family.

Assume to the contrary that $c_w>1$.
There is a finite family $\mathcal F$ for which the vectors on the line span $\Z w$, both signs occur, and the sum defining $c_w$, restricted to $\mathcal F$, is $b>1$.
We consider the corresponding positions in $E=U(-V)$, distinguishing those from $U$ and those from $-V$ even if the labels coincide after the change of sign.
For the $s$ labels of positive limiting multiplicity on this line, let $d_iw$ be their vectors in $E$ and $m\alpha_i+o(m)$ their multiplicities in this family.
Then $d_i\in\N$, $\alpha_i>0$, $\sum_i d_i\alpha_i=b$, and $\gcd_i d_i=1$.
Thus $w\in\theta(\Z^s)\subseteq\tfrac1m\theta(\ker\pi)$ for this list of $s$ labels.
Since $\sum_i\lfloor m\alpha_i/b\rfloor d_iw=mw+O(1)$, Claim~\ref{cl:lift} with $z=w$ yields integers $a_i=\lfloor m\alpha_i/b\rfloor+O(1)$ such that $\sum_i d_i a_i=m$ and $\pi(a)=0$.
The corresponding zero-sum subsequence of $E$ has length $\sum_i a_i\le m<k$.
Since $0<\alpha_i/b<\alpha_i$ for each $i$, a positive proportion of each of the indicated multiplicities from $U$ and $V$ is interchanged by Lemma~\ref{lem:exchange}, and a positive proportion of each is retained.
Thus the new minimal zero-sum sequence in place of $U$ contains multiples of $w$ of both signs with positive limiting multiplicities, a contradiction.

For a finite family $\mathcal F\subseteq\mathcal T$ let
\[
 Z_{\mathcal F}=\sum_{T\in\mathcal F}q_T\sum_{g\mid T}[0,v_g]
 =\tfrac12\sum_{T\in\mathcal F}q_T\sum_{g\mid T}[-v_g,v_g],
\]
where the intervals denote line segments and the equality follows from $\sum_{g\mid T}v_g=0$ for all $T\in\mathcal F$.
Let $Z$ be the closure of the union of the $Z_{\mathcal F}$.
By \eqref{eq:plane} and \eqref{eq:mass}, $Z$ is compact.
Moreover, $0$ is an interior point of $Z$, since otherwise all vectors would lie on one line, whence both signs would occur on this line and $c_w\ge2\kappa>1$.

\begin{lemma}\label{th:interior}
We have $\operatorname{int}(Z)\cap\Lambda=\{0\}$ and $c_w\le1$ for every line $\R w$.
\end{lemma}
\begin{proof}
Assume to the contrary that $0\ne z\in\Lambda$ is an interior point of $Z$.
There is a finite family $\mathcal F\subseteq\mathcal T$ such that $z\in\Lambda_{\mathcal F}$, $b=\sum_{T\in\mathcal F}q_T>1/2$, and $z$ is an interior point of $Z_{\mathcal F}$.
Indeed, the vertices of a small triangle containing $z$ in its interior can be approximated by points of the union of the $Z_{\mathcal F}$, and the family can be enlarged in view of \eqref{eq:mass}.
Let $0<\alpha<1$ be such that $z/\alpha$ belongs to the boundary of $Z_{\mathcal F}$.
Since each edge of $Z_{\mathcal F}$ is parallel to an integral vector, there is a nonzero integral linear form $f$ assuming its maximum on $Z_{\mathcal F}$ at $z/\alpha$.

For every $T\in\mathcal F$ we consider $\lfloor\alpha m q_T\rfloor$ factors of type $T$, which is possible since $\alpha<1$ and $q_T>0$.
In the representation of $z/\alpha$ by the segments $[0,v_g]$, the endpoint $v_g$ must be used if $f(v_g)>0$, and $0$ if $f(v_g)<0$.
Thus, from these factors we form a subsequence consisting of all terms with $f(v_g)>0$ and, for $f(v_g)=0$, the proportion prescribed by this representation, rounding down.
If $a$ is the vector of multiplicities of its labels, then $\theta(a)=mz+O(1)$.
By Claim~\ref{cl:lift}, the sum in $G$ can be made zero by adjoining subsequences of a bounded number of further factors.
Indeed, for a change by $1$ or $-1$ in the multiplicity of $g$, we adjoin $g$ or its complement in a further factor containing $g$, since the latter has sum $-g$.
These factors can be taken with distinct indices, since for each $T\in\mathcal F$ there are still $(1-\alpha)m q_T+o(m)$ factors of type $T$.

We consider factorizations of the resulting zero-sum sequence and of its complement in the product of all the factors used.
Only $O(1)$ factors in the two factorizations contain a term from one of the further factors.
In each other factor the nonzero values of $f$ have the same sign and their sum is divisible by $m$.
Since the sum of the absolute values is $O(m)$, all but $O(1)$ factors consist entirely of terms with $f(v_g)=0$.
If the vectors on this line all have the same sign, then the same argument with a second independent integral form shows that there are only $O(1)$ such factors.
Otherwise $c_w\le1$ on this line, whence there are at most $\alpha m/2+O(1)$ such factors, each of length at least two.
Since $b\le\kappa$, $\alpha<1$ and $k/m\to\kappa$, the $\alpha mb+O(1)$ factors, including the further factors, form a proper subproduct for all sufficiently large $m$.
Thus $\alpha mb+O(1)\le\alpha m/2+O(1)$ by Part~1 of Lemma~\ref{lem:exchange}, a contradiction to $b>1/2$.

It remains to show that $c_w\le1$ if only one sign occurs on $\R w$.
For each type the sum of the vectors on the line and the sum of the remaining vectors are negatives of each other.
Hence $\pm c_w w\in Z$, and $c_w>1$ would imply $w\in\Lambda\cap\operatorname{int}(Z)$, a contradiction.
\end{proof}

We identify $\Lambda$ with $\Z^2$ by means of a basis.
For every finite $\mathcal F\subseteq\mathcal T$ and all sufficiently large $m$ depending on $\mathcal F$, we have $\theta(a)\in m\Lambda_{\mathcal F}\subseteq m\Lambda$ whenever $\pi(a)=0$.
Thus both coordinates of $\theta(a)$ with respect to this basis are divisible by $m$.
In sums over the primitive vectors $u$ of $\Lambda$ we consider only one of $u$ and $-u$.
If $\R u$ contains vectors from $\mathcal T$, then $w=\pm a_u u$ with $a_u\in\N$.
Otherwise we set $c_u=0$ and $a_u=1$.
Then $P=\sum_u b_u[-u,u]\subseteq Z=\sum_u a_u b_u[-u,u]$, where $b_u=c_u/2$ and both sums converge absolutely by \eqref{eq:plane} and \eqref{eq:mass}.
For $T\in\mathcal T$ we call $D(T)=\sum_{g\mid T}d(v_g)$ the weight of $T$.

\begin{proposition}\label{prop:three}
We have
\begin{equation}\label{eq:three}
 \sum_{T\in\mathcal T}q_TD(T)=\sum_u c_u\le3 .
\end{equation}
If equality holds in \eqref{eq:three}, then $a_u=1$ for every $u$ with $c_u>0$ and there is a basis $(x,y)$ of $\Lambda$ such that $c_x=c_y=c_{x+y}+c_{x-y}=1$.
If, in addition, $\mathcal T$ is finite, then $v_g\mapsto g$ induces an isomorphism $\Lambda/m\Lambda\to G$ for all sufficiently large $m$ along the subsequence.
\end{proposition}
\begin{proof}
By Lemma~\ref{th:interior}, $0$ is an interior point of $P$ and no primitive vector $x$ is in the interior of $P$.
Hence for each such $x$ there is a real linear form $f_x$ with $f_x(x)=1$ and
\begin{equation}\label{eq:support}
 \sum_u b_u |f_x(u)|=\max_{v\in P} f_x(v)\le1.
\end{equation}
We may suppose that $f_{-x}=-f_x$, and we set $s=\sum_u b_u$.

Suppose first that $f_x(y)=0$ for some basis $(x,y)$.
Then $|f_x(u)|\ge1$ for $u\ne\pm y$, whence $s\le1+b_y\le3/2$ by \eqref{eq:support}.
If $s=3/2$, then $b_y=1/2$ and every other $u$ with $b_u>0$ has the form $x+jy$ up to sign, where $j\in\Z$.
Let $p_j=b_{x+jy}$ and $t=-f_y(x)$.
Then $\sum_j p_j=1$ and, by \eqref{eq:support} for $y$, we have $\sum_j p_j|j-t|\le1/2$.
This sum is linear in $t$ between consecutive integers and its value at any integer $h$ is at least $1-p_h\ge1/2$.
Hence equality holds for some $h\in\Z$, whence $p_h=1/2$ and $p_{h-1}+p_{h+1}=1/2$.
Replacing $x$ by $x+hy$, we obtain the assertion on the $c_u$.

Suppose next that $f_x(y)f_y(x)<0$ for some basis $(x,y)$.
Replacing $y$ by $-y$ if necessary, we may assume that $f_x(y)=t>0$ and $f_y(x)=-r<0$.
For $u=ix+jy$ let $l(u)=|i+tj|+|j-ri|$, and for $a\in\R$ let $a_+=\max\{a,0\}$.
If $i,j>0$ and $l(u)<2$, then $i=1$ and
\[
 \sum_{j\ge1}(1-tj-|j-r|)_+<\sum_{j\ge1}(1-|j-r|)_+=\min\{1,r\}.
\]
Similarly, if $i>0>j$ and $l(u)<2$, then $j=-1$ and the corresponding sum is less than $\min\{1,t\}$.
Since $x$ and $y$ contribute $(1-r)_++(1-t)_+$, we obtain $\sum_u(2-l(u))_+<2$.
Thus, by \eqref{eq:support} for $x$ and $y$, $2s\le\sum_u b_u l(u)+\tfrac12\sum_u(2-l(u))_+<3$.

So we may assume that $f_x(y)$ and $f_y(x)$ have the same nonzero sign for every basis $(x,y)$.
We show that there is a basis $(x,y)$ such that, with $z=-x-y$, we have $f_x(y),f_y(z),f_z(x)<0$.
Let $(x,y)$ be a basis and $z=-x-y$.
Since $f_x(y)+f_x(z)=-1$ and the analogous equations hold for $y,z$, at most one of $f_x(y),f_y(z),f_z(x)$ is positive.
If $f_x(y)>0$, we replace $(x,y,z)$ by $(x,-y,y-x)$ and proceed analogously for the other two pairs.
Since $f_x(-y)<0$, the same pair of directions cannot be used twice in succession.

We show that this procedure terminates.
Since $P$ contains a disk about zero, the norms of the forms $f_x$ are bounded by some $B$.
For $\|x\|\le\|y\|$, the component of $y$ perpendicular to $x$ has length $1/\|x\|$, whence
\[
 \left|f_x(y)-\frac{x\cdot y}{\|x\|^2}\right|\le\frac B{\|x\|},\qquad
 |x\cdot y|^2=\|x\|^2\|y\|^2-1.
\]
Thus $f_x(y)$ and $x\cdot y$ have the same sign for $\|y\|>B+2$.
Since $\|x+y\|^2-\|y-x\|^2=4x\cdot y$, the sum of the squared norms decreases apart from finitely many triples.
An infinite sequence of replacements would therefore have bounded norms and contain a cycle of triples of directions.
Let $(x,y,z)$ be a triple on this cycle for which the sum of the squared norms is maximal.
Then the two replacements leading to and from this triple correspond to distinct unordered pairs of directions, since an immediate return is excluded.
For the replacement of $(a,b,-a-b)$ by $(a,-b,b-a)$ leading to this triple, we have $\|b-a\|^2-\|a+b\|^2=-4a\cdot b\ge0$, whence $a\cdot(-b)\ge0$.
Relabeling the common vector as $x$ and the other one in the next replacement as $y$, we have $x\cdot z\ge0$ and $-4x\cdot y\le0$ by maximality.
Thus $0\le x\cdot y+x\cdot z=-\|x\|^2$, a contradiction.

For this choice of $x,y,z$ with $f_x(y),f_y(z),f_z(x)<0$, let $s_x$ be the sum of the $b_u$ with $u=iy-jz$, $i,j>0$, up to sign, and let $s_y,s_z$ be defined cyclically.
The three sectors partition the directions distinct from those of $x,y,z$.
After relabeling if necessary, we may assume that $s_x=\min\{s_x,s_y,s_z\}$.
Let $f_x(y)=-t$ and $f_x(z)=t-1$, where $0<t<1$.
Then $|f_x(u)|\ge2-t$ in the sector corresponding to $s_y$ and $|f_x(u)|\ge1+t$ in that corresponding to $s_z$.
By \eqref{eq:support},
\[
 s\le1+(1-t)b_y+tb_z+s_x-(1-t)s_y-ts_z\le3/2 .
\]
If $s=3/2$, then $s_x=s_y=s_z$, whence the same argument for all three directions yields $b_x=b_y=b_z=1/2$.

It remains to show that $a_u=1$ whenever $s=3/2$ and $c_u>0$.
In $P$ the sum of $x/2$ and the endpoints with nonnegative $x$-coordinate of the two diagonal segments has the form $x+\lambda y$ with $|\lambda|\le1/2$.
If $a_x>1$, then $Z$ contains $(1+a_x)x/2$, since $-\lambda y\in[-y/2,y/2]$.
Thus $x$ is an interior point of $Z$, a contradiction to Lemma~\ref{th:interior}.
Similarly, $a_y=1$.
If both diagonals have positive weight, then $|\lambda|<1/2$, whence either diagonal can be extended by a sufficiently small amount, cancelling the $y$-coordinate as before, if the corresponding $a_u$ exceeds one.
This would again imply $x\in\operatorname{int}(Z)$.
If only one diagonal $u$ has positive weight, then $(1+a_u)u/2\in Z$, whence $a_u=1$ by Lemma~\ref{th:interior}.

Finally, suppose that $\mathcal T$ is finite and $s=3/2$.
Then $\Lambda=\Lambda_{\mathcal T}$ for all sufficiently large $m$, and the vectors span $\Lambda$ since $a_x=a_y=1$.
By the definition of $\Lambda_{\mathcal T}$, every relation among the labels in $G$ is a relation among their vectors modulo $m\Lambda$.
Thus the subgroup of $G$ generated by the labels maps onto $\Lambda/m\Lambda$.
Since $|\Lambda/m\Lambda|=m^2=|G|$, this subgroup coincides with $G$ and the inverse isomorphism is as asserted.
\end{proof}

In a bounded product of prescribed types every zero-sum subsequence has vector sum zero for all sufficiently large $m$, since the vector sum is bounded and divisible by $m$.
If equality holds in \eqref{eq:three} and $\mathcal T$ is finite, we identify the labels with their vectors by Proposition~\ref{prop:three}.

\begin{lemma}\label{lem:none}
There is at least one pair in $\mathcal T$.
\end{lemma}
\begin{proof}
Assume to the contrary that $\mathcal T$ contains no pair.
Since $D(T)\ge |T|\ge3$ for every $T\in\mathcal T$, it follows from \eqref{eq:mass} and Proposition~\ref{prop:three} that $3\le3\kappa\le\sum_T q_T|T|\le\sum_T q_TD(T)\le3$.
Thus $\kappa=1$, all types are triples of weight three, and $\mathcal T$ is finite by \eqref{eq:plane}.
By Proposition~\ref{prop:three}, there is a basis $(b,c)$ of $\Lambda$ such that all terms of these triples belong to $\{\pm b,\pm c,\pm(b+c),\pm(b-c)\}$.
Reducing modulo $2\Lambda$, we see that each triple contains a term from each axis and one from a diagonal.

We show that any two distinct triples in $\mathcal T$ are negatives of each other.
Since the terms on the axes determine the third term, the product of the two triples is divisible by a pair.
If the complement of this pair were minimal zero-sum, then replacing the two triples by the pair and its complement would increase the number of pairs in a factorization of length $k$, a contradiction.
Thus the complement has length four and is a product of two pairs, whence the assertion follows.
Consequently, there is a triple $W=xy(-h)$ with $h=x+y$ such that $l=n(W)+n(-W)$ satisfies $l/m\to1$.

We consider the distribution of the terms of these $l$ triples in $U$ and $V$.
Each triple has one term in one sequence and two in the other.
If both $W$ and $-W$ occur, then opposite terms belong to different sequences by minimality, whence the assignment of the terms of one triple determines that of all the others.
Suppose that only $W$ occurs.
If two different terms of $W$ occur as single terms in $U$, then $W\mid V$, a contradiction.
The same holds with $U,V$ interchanged.
Moreover, if there are single terms in both $U$ and $V$, then they are distinct, since otherwise $W$ divides both sequences.
Thus, after interchanging $U,V$ or $W,-W$ and relabeling the terms of $W$ if necessary, we may assume the following.
In $t\ge l/2$ triples, either $x,y$ belong to $U$ and $-h$ to $V$, or $-x,-y$ belong to $V$ and $h$ to $U$.
The former assignment occurs at least once, and in the remaining $s=l-t$ triples, $x$ belongs to $U$ and $y,-h$ to $V$.
Since any two terms of $W$ form a basis of $G$, so does $(x,y)$.

Let $a=m-\vg_x(E)$ and $c=m-\vg_h(E)$.
Then $x^l h^l y^t(-y)^s\mid E$, and $\hgt(E)\le m$ by Lemma~\ref{lem:exchange} and the minimality of $U,V$.
Hence $0\le a,c\le A=m-l=o(m)$.
For every zero-sum subsequence $T\mid E$ of length at most $m$ we have
\begin{equation}\label{eq:h}
 h\mid T\quad\Longrightarrow\quad\vg_x(T)\ge m-a\quad\text{or}\quad\vg_y(T)\ge t .
\end{equation}
Indeed, otherwise the interchange in Lemma~\ref{lem:exchange} can be made in such a way that $-h$ is moved from $V$ to $U$ while $x,y$ are retained in $U$.
Then the new minimal zero-sum sequence contains $W$ and has length at least $k>3$, a contradiction.
In particular, $c\ge1$, since $h^m\mid E$ would contradict \eqref{eq:h}.
If $s>0$, then the same argument with the assignment of $x$ to $U$ and $y,-h$ to $V$ shows that
\begin{equation}\label{eq:x}
 x\mid T\quad\Longrightarrow\quad\vg_h(T)\ge m-c\quad\text{or}\quad\vg_{-y}(T)\ge s .
\end{equation}

We may suppose that there is no such $T$ over $\langle x\rangle$ with $0<\vg_x(T)<\vg_x(E)$.
If $s>0$, this follows from \eqref{eq:x}.
If $s=0$, then $\vg_x(E),\vg_y(E)\ge l$, and we may interchange $x,y$ and redefine $a$ accordingly.
If the assertion fails for both $x$ and $y$, then the two subsequences are disjoint since $\langle x\rangle\cap\langle y\rangle=\{0\}$ and $0\nmid S$.
The interchange for $x$ does not change the positions on $\langle y\rangle$ or the position of $-h$ in $V$.
Thus we may make the two interchanges successively, moving both $x,y$ from $U$ to $V$ while retaining $-h$ in $V$, a contradiction.

Let $R$ be the subsequence of $E$ consisting of all terms distinct from $x,h,y,-y$.
We estimate the first coordinate of $\sigma(R)$ with respect to the basis $(x,y)$.
If $1\ne B\mid R$, $d=|B|$, and $\sigma(B)=ux+vy$, then
\begin{equation}\label{eq:coord}
 d\le u,v<m,\quad u+v-d\ge c
 \quad\Longrightarrow\quad u-v\ge t\quad\text{or}\quad v-u\ge m-a .
\end{equation}
Indeed, suppose that both alternatives fail and let $M=\max\{u,v,c\}$.
Since $c=o(m)$ and $t\ge l/2$, we have $0\le M-u<m-a$ and $0\le M-v<t$.
Moreover, $M\le u+v-d$, whence $Bh^{m-M}x^{M-u}y^{M-v}\mid E$ has sum zero and length $m+d+M-u-v\le m$, a contradiction to \eqref{eq:h}.
If $B$ is over $\langle x\rangle$ and $d\le u<m$, then $u\le a$, since otherwise $Bx^{m-u}$ would contradict our assumption on $\langle x\rangle$.
If $u=-r<0$, $r<m-a$, $v\ge0$, and $d+r+v\le m$, then $v\ge s$, since otherwise $Bx^r(-y)^v$ would contradict \eqref{eq:x}.

Thus every term of $R$ with nonzero first coordinate has a representative of one of the following forms.
\[
 \begin{array}{lll}
 (1)&u,v\ge1,&u+v\le c,\\
 (2)&u\ge1,\ v\le0,&u-v\le a,\\
 (3)&u=-r<0,\ v\ge1,&r+v\le m-t,\ v\ge s .
 \end{array}
\]
Indeed, let $1\le u<m$ and $0\le v<m$.
If $v=0$, then (2) holds, and if $v>0$ and $u+v>c$, then \eqref{eq:coord} yields (3) or (2) according as $m$ is subtracted from $u$ or $v$.

For the terms in (1) the sum of $u+v-1$ is at most $c-1$.
Otherwise let $B$ consist of the terms up to the first partial sum which is at least $c$, and denote the sums of their two coordinates by $u,v$ and the length by $d$.
Then $d\le u,v\le u+v-d\le2c=o(m)$ and $u+v-d\ge c$, a contradiction to \eqref{eq:coord}.

For the terms in (2) the sum of $u-v$ is at most $a$.
Indeed, for the first partial sum exceeding $a$ we would have $d\le u$ and $a<u-v\le2a=o(m)$.
If $v<0$, this contradicts \eqref{eq:coord} with $u,v+m$, and if $v=0$, all terms belong to $\langle x\rangle$, whence $u\le a$, a contradiction.

Finally, we show that the sum of $r+v$ for the terms in (3) is at most $m-t$.
Otherwise let $B$ consist of the terms up to the first partial sum exceeding $m-t$.
Then $d\le\min\{r,v\}$ and $m-t<r+v\le2(m-t)\le m+A$.
Moreover, $r\le2A$, since for both the last term and the preceding partial sum we have $v\ge s$ and hence $r\le m-t-s=A$.
If $v<m$, then $m-r-v<t$ and $r+v-m\le A$, a contradiction to \eqref{eq:coord} with $m-r,v$.
If $v\ge m$, then $m\le2(m-t)$ and $t\le m/2$, whence $s=m-A-t\ge m/2-A>A$ for all sufficiently large $m$.
Thus $v-m\le A<s$ and $Bx^r(-y)^{v-m}$ has sum zero and length $d+r+v-m=o(m)$, a contradiction to \eqref{eq:x}.

Consequently the sum of $r$ in (3) is at most $m-t-s=A$, and the first coordinates of the terms of $R$ sum to an integer in $[-A,a+c-1]$.
But $\sigma(E)=0$ implies that this integer is congruent to $a+c$ modulo $m$, a contradiction since $A,a,c=o(m)$.
\end{proof}

\begin{proposition}\label{prop:twotypes}
There are at least two distinct pairs in $\mathcal T$.
\end{proposition}
\begin{proof}
Assume to the contrary that $x(-x)$ is the only pair in $\mathcal T$, and let $p=q_{x(-x)}>0$.
We first show that $x\mid W$ or $-x\mid W$ for each triple $W=u_1u_2u_3\in\mathcal T$ whose vectors span the plane.
Let $t$ be the smallest positive integer such that $tv_x=\sum_j a_jv_{u_j}$ and $tx=\sum_j a_ju_j$ for some $a_1,a_2,a_3\in\Z$.
Such a $t$ exists and is bounded, since multiplication by $|\det(v_{u_1},v_{u_2})|$ suffices for the first relation and further multiplication by $|\ker\varphi|$ ensures the second.
Since $\sigma(W)=0$ and all vector relations on $W$ are multiples of $(1,1,1)$, we may suppose that $\min_j a_j=0$, whence the $a_j$ are uniquely determined and bounded.
Let $r=\max_j a_j$ and $A=\prod_j u_j^{a_j}$.
Both $A$ and $W^rA^{-1}$ are zero-sum free, since the vectors of the distinct terms of either sequence are linearly independent.
Thus any nonempty zero-sum subsequence of $A(-x)^t$ contains all $t$ terms $-x$ by the minimality of $t$, whence $A(-x)^t\in\A(G)$.
Similarly, $(W^rA^{-1})x^t\in\A(G)$.
By Part~1 of Lemma~\ref{lem:exchange}, $r+t\le2$ and hence $r=t=1$.
Thus $x$ is the sum of a nonempty proper subsequence of $W$, proving the assertion.

Let $a$ be the sum of the $q_W$ over all such triples.
Then $2p+a\le c_{v_x}\le1$ by Lemma~\ref{th:interior}.
For a triple whose vectors lie on a line $\R w$, the positive and negative multiples of $w$ cancel, whence its weight is even and at least four.
Thus, by Proposition~\ref{prop:three},
\[
 3\ge\sum_T q_TD(T)\ge 2p+3a+4(\kappa-p-a)=4\kappa-2p-a\ge3 .
\]
Consequently $\kappa=1$, $2p+a=1$, and every type apart from the pair and the triples spanning the plane has weight four and no term on $\R v_x$.
Since all types have length at most four, $\mathcal T$ is finite.
Identifying the labels with their vectors by Proposition~\ref{prop:three}, we have $d(x)=1$ and there is a basis $(x,y)$ such that $c_y=c_{x+y}+c_{x-y}=1$.
Indeed, if $x$ is a diagonal in Proposition~\ref{prop:three}, then $c_x=1$ implies that the other diagonal has weight zero, and either of the two original basis vectors can be used as $y$.

We determine the types of weight four.
On a single line the only possibility, up to sign, is $v^2(-2v)$ with $v$ primitive, since the positive and the negative multiples each have total weight two and no pair divides the sequence.
Every other type of weight four has length four and consists of primitive vectors on the lines of $y,x+y,x-y$.
Comparing the $x$-coordinates, we see that the two diagonal directions occur equally often and with the same sign in the $y$-coordinate, since no two terms are opposite.
Thus the only possibilities are $T_0=y^2(x-y)(-x-y)$ and $-T_0$.
The triples spanning the plane have weight three, whence each contains one term on each axis and one on a diagonal, as is seen by reduction modulo $2\Lambda$.
Thus both these triples and the types $\pm T_0$ contribute equally to $c_y$ and $c_{x+y}+c_{x-y}$.

Suppose that there is a triple on a single line.
Since $c_y=c_{x+y}+c_{x-y}$, there is such a triple on $\R y$ and one on a diagonal $\R z$.
Changing signs if necessary, we may assume that $x+y+z=0$.
We consider the product of these two triples and two pairs $x(-x)$.
The subsequence of all positive multiples of $x,y,z$ and its complement both have sum zero, since each has weight two on each of the three lines.
In any factor of either sequence the weights on the three lines are equal and positive.
Hence each sequence has at most two factors, and the one containing $2y$ or $-2y$ is minimal zero-sum.
This yields a factorization of length at most three, a contradiction to Part~1 of Lemma~\ref{lem:exchange}.

It follows that $s=q_{T_0}+q_{-T_0}=(1-a)/2=p>0$.
Let $\mathcal E$ be the set of terms in $E$ arising from assignments to $U,V$ of positive limiting multiplicity.
Replacing $x$ by $-x$ if necessary, we may suppose that $x\mid U$ and $-x\mid V$.
By minimality, all terms $x,-x$ of $S$ contribute $x$ to $E$, whence $\vg_x(E)\ge m-o(m)$.
If $g,h\in\mathcal E\setminus\{x\}$, then $g+h\notin\{-x,2x\}$.
Indeed, otherwise $ghx$ or $(gh)^jx^{m-2j}$ with $j=\lfloor\eta m\rfloor$ and $\eta>0$ sufficiently small would be a zero-sum subsequence $T\mid E$ with $|T|\le m$ and $0<\vg_x(T)<\vg_x(E)$, a contradiction to Lemma~\ref{lem:exchange}.

Changing the sign of $y$ if necessary, we may assume that $y\in\mathcal E$.
Since $s>0$, both diagonals occur.
From $y+(-x-y)=-x$, $(x+y)+(x-y)=2x$, and $(-x+y)+(-y)=-x$, we obtain in turn $x+y,-x+y\in\mathcal E$ and $-y\notin\mathcal E$.
Hence $\vg_y(E)\ge(a+2s)m-o(m)=m-o(m)$ and each of $x+y,-x+y$ has multiplicity at least $sm-o(m)$ in $E$.
Thus, for $j=\lfloor sm/2\rfloor$, $y^{m-2j}(x+y)^j(-x+y)^j\mid E$ is a zero-sum subsequence of length $m$.
In a factor of type $T_0$ or $-T_0$ with an assignment of positive limiting multiplicity, the two diagonal terms belong to one of $U,V$ and the other two terms to the other sequence.
The subsequence can be chosen to contain both diagonal positions of this factor and neither of the other two positions.
The interchange in Lemma~\ref{lem:exchange} then places the entire factor in a minimal zero-sum sequence of length at least $k>4$, a contradiction.
Thus the assertion follows from Lemma~\ref{lem:none}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:basis}]
By Proposition~\ref{prop:twotypes} there are two distinct pairs $x(-x),y(-y)\in\mathcal T$.
After passing to a subsequence and changing signs if necessary, we may suppose that $xy\mid U$ and $(-x)(-y)\mid V$.
We first show that $v_x,v_y$ are linearly independent.
Otherwise an integral relation between $v_x$ and $v_y$, multiplied by $|\ker\varphi|$, yields a nonempty zero-sum sequence $A$ of bounded length consisting of terms from $\{\pm x,\pm y\}$, with at most one sign of each.
Since $x(-x)\ne y(-y)$ and $\ord(x),\ord(y)\to\infty$ by \eqref{eq:size} and the positive limiting multiplicities, neither $A$ nor $-A$ is divisible by a pair.
Thus factorizations of $A$ and $-A$ together have length at most $2|A|/3$, whereas $A(-A)$ is a product of $|A|$ indexed pairs, a contradiction to Lemma~\ref{lem:exchange}.

For each label $g$ in $\mathcal T$ let $s_g$ be the smallest positive integer such that $s_g v_g=i_g v_x+j_g v_y$ and $s_g g=i_g x+j_g y$ for some $i_g,j_g\in\Z$, and let $l_g=|i_g|+|j_g|$.
Since $|\ker\varphi|\,|\det(v_x,v_y)|$ suffices for both relations and $s_g$ determines $i_g,j_g$ uniquely, we may assume, by a diagonal argument, that these integers are independent of $m$ for all sufficiently large $m$ depending on $g$.

Let $T\in\mathcal T$ and let $h$ be a common positive multiple of the $s_g$ with $g\mid T$.
For each position $g$ of $T$, the corresponding $h$ terms of $T^h$ form $h/s_g$ subsequences $g^{s_g}$.
Each of these can be completed to a zero-sum sequence by adjoining $|i_g|$ terms from $\{x,-x\}$ and $|j_g|$ from $\{y,-y\}$, with signs determined by $i_g,j_g$.
We show that each resulting sequence is minimal zero-sum.
Since $v_x,v_y$ are linearly independent and all vector sums under consideration are bounded, the adjoined terms alone are zero-sum free.
Thus a nonempty zero-sum subsequence has vector sum zero and contains all $s_g$ terms of $g^{s_g}$ by the minimality of $s_g$.
Comparing the coordinates with respect to $(v_x,v_y)$, we see that it contains all adjoined terms as well.

Since $\sum_{g\mid T}v_g=0$, we have $\sum_{g\mid T}h i_g/s_g=\sum_{g\mid T}h j_g/s_g=0$.
Hence the adjoined terms form $\tfrac12\sum_{g\mid T}h l_g/s_g$ pairs, and by Part~1 of Lemma~\ref{lem:exchange} we obtain
\[
 \sum_{g\mid T}\frac h{s_g}\ge h+\frac12\sum_{g\mid T}\frac{h l_g}{s_g},
 \qquad\text{whence}\qquad \sum_{g\mid T}\frac{2-l_g}{s_g}\ge2 .
\]
A summand $(2-l_g)/s_g$ is positive only if $l_g=1$, in which case $v_g\in\R v_x\cup\R v_y$ and $(2-l_g)/s_g\le1\le d(v_g)$.
Hence, summing the inequalities over $T\in\mathcal T$ with weights $q_T$, we obtain by \eqref{eq:mass} and Lemma~\ref{th:interior} that
\[
 2\le2\kappa\le\sum_T q_T\sum_{g\mid T}\frac{2-l_g}{s_g}
 \le c_{v_x}+c_{v_y}\le2 .
\]
Consequently $c_{v_x}=c_{v_y}=1$ and $s_g=l_g=d(v_g)=1$ for every $g$ with $v_g$ on either line.
For $\varepsilon>0$ there is a finite family $\mathcal F\subseteq\mathcal T$ for which both sums defining $c_{v_x}$ and $c_{v_y}$, restricted to $\mathcal F$, exceed $1-\varepsilon$.
For all sufficiently large $m$ depending on $\mathcal F$, the labels in $\mathcal F$ on these lines represent elements of $\{\pm x,\pm y\}$, since $s_g=l_g=1$.
Since $xy\mid U$ and $(-x)(-y)\mid V$, the terms $\pm x$ of $S$ contribute $x$ to $E$ and the terms $\pm y$ contribute $y$.
Since $d(v_g)=1$ on both lines, it follows from the definition of $q_T$ that $\liminf_{m\to\infty}\min\{\vg_x(E),\vg_y(E)\}/m\ge1-\varepsilon$.
Since $\varepsilon>0$ was arbitrary, we have $\vg_x(E),\vg_y(E)\ge m-o(m)$.
By Part~2 of Lemma~\ref{lem:exchange}, $\vg_x(E)\le\ord(x)$ and $\vg_y(E)\le\ord(y)$, whence $\ord(x)=\ord(y)=m$ for all sufficiently large $m$ since every proper divisor of $m$ is at most $m/2$.

We show that $(x,y)$ is a basis of $G$.
Assume to the contrary that $q=|\langle x\rangle\cap\langle y\rangle|>1$ and let $r=(m/q)\lfloor q/2\rfloor$.
Then $m/3\le r\le m/2$ and $rx\in\langle y\rangle\setminus\{0\}$, whence $rx+sy=0$ for some $s\in[1,m-1]$.
Replacing $(r,s)$ by $(m-r,m-s)$ if necessary, we may assume that $r+s\le m$ and $m/3\le r\le2m/3$.
Thus $s\le2m/3$ and $x^r y^s\mid E$ is a zero-sum subsequence of length at most $m$ with $0<r<\vg_x(E)$, a contradiction to Lemma~\ref{lem:exchange}.
Hence $\langle x\rangle\cap\langle y\rangle=\{0\}$ and $G=\langle x\rangle\oplus\langle y\rangle$.

If the assertion failed for this $K$, then for each $j\in\N$ there would be an $m\ge j$ and a factorization as in the theorem with $\min\{n(x(-x)),n(y(-y))\}<m/j$ for every basis $(x,y)$ with $xy\mid U$ and $(-x)(-y)\mid V$.
But along the subsequence constructed above, $n(x(-x))/m$ and $n(y(-y))/m$ both tend to positive limits, a contradiction.
\end{proof}

\section{The catenary degree of \texorpdfstring{$C_m^2$}{C m squared} for large \texorpdfstring{$m$}{m}}\label{sec:axes}

Let $S=UV=W_1\cdot \ldots \cdot W_k$ be as in \eqref{eq:main} and suppose that, for a basis $(x,y)$ of $G$ and some $\delta\in(0,1/4)$, we have
\begin{equation}\label{eq:abundant}
 n(x(-x))\ge\delta m\qquad\text{and}\qquad n(y(-y))\ge\delta m \,.
\end{equation}
Changing the signs of $x$ and $y$ if necessary, we may assume that $xy\mid U$ and $(-x)(-y)\mid V$.
Since $U,V\in\A(G)$ and $|U|,|V|>m$, it follows that $\vg_x(E)=\vg_x(S)+\vg_{-x}(S)$ and $\vg_y(E)=\vg_y(S)+\vg_{-y}(S)$.
We use the basis $(x,y)$ for $\widetilde g$ and $\|g\|_m$, and all estimates in the following three lemmas are for $m\to\infty$ with constants depending only on $\delta$.

In the proof of Lemma~\ref{lem:length} some of the factors $x(-x)$ and $y(-y)$ will be replaced.
Thus we need the following lemma also for factorizations in which the multiplicities of these two factors are smaller than in \eqref{eq:abundant}.

\begin{lemma}\label{lem:axes}
Let $S=W_1\cdot \ldots \cdot W_k$ be any factorization of length $k$ with $n(x(-x)),n(y(-y))\ge\delta m/2$, and let $r_i=|(W_i)_{\{\pm x,\pm y\}}|$ for $i\in[1,k]$.
Then
\begin{equation}\label{eq:bounded}
 \sum_{i=1}^k|r_i-2|=O(1)\qquad\text{and}\qquad m-\vg_x(E),\,m-\vg_y(E)=O(1) \,.
\end{equation}
Moreover, there is a positive integer $q$, depending only on $\delta$, such that for all but $O(1)$ indices $i\in[1,k]$ we have $r_i=2$ and, for each $g\in\supp(W_i)\setminus\{\pm x,\pm y\}$,
\begin{equation}\label{eq:diagonal}
 dg=\pm x\pm y\quad\text{for some}\quad d\mid q\quad\text{with}\quad \gcd(d,m)=1 \,.
\end{equation}
If in each such $W_i$ we replace $\pm x,\pm y$ by the corresponding signed unit vectors and $g$ as in \eqref{eq:diagonal} by $(\pm1/d,\pm1/d)$ with the same signs, then the sum of the resulting sequence in $\Q^2$ is zero.
\end{lemma}

\begin{proof}
We first show that $|S_H|\le m$ for $H\in\{\langle x\rangle,\langle y\rangle\}$.
By symmetry it suffices to consider $H=\langle x\rangle$.
Let $A=E_Hx^{-2}$.
We assert that $-x\notin\Sigma^*(A)$.
Indeed, if $T\mid A$ is of minimal length with $\sigma(T)=-x$, then $T$ is zero-sum free, whence $|T|\le\D(H)-1=m-1$ by Lemma~\ref{lem:known}.
Thus $xT\mid E$ is a zero-sum sequence of length at most $m$ with $0<\vg_x(xT)<\vg_x(E)$, a contradiction to Lemma~\ref{lem:exchange}.

Let $H_0$ be the stabilizer of $\Sigma^*(A)$ in $H$ and let $h=|H_0|$.
In $H/H_0$ every term of $A$ not belonging to $H_0$ increases the number of subsequence sums by at least one, since an element stabilizing the set of subsequence sums of an initial segment also stabilizes the set of all subsequence sums.
Thus $|A|-|A_{H_0}|\le m/h-2$, since $\Sigma^*(A)\ne H$.
Both $U_{H_0}$ and $V_{H_0}$ are zero-sum free by the minimality of $U,V$ and $|U|,|V|>m$.
Hence $|A_{H_0}|\le2(h-1)$ by Lemma~\ref{lem:known}, and we obtain $|S_H|=|A|+2\le m/h+2(h-1)\le m$, where the last inequality follows from $1\le h\le m/2$.

Next we verify \eqref{eq:bound} for $g_1=x$, $g_2=y$ with $B=1$ and $\delta/10$ instead of $\delta$.
Let $J\subseteq[1,k]$, $A\mid W_J$ and $a,b\in\Z$ with $|J|,|a|,|b|\le\delta m/10$ and $\sigma(A)=ax+by$.
If $J=\emptyset$, then $a=b=0$ by the independence of $x,y$.
Otherwise, since $\delta m/2-|J|\ge\max\{|a|,|b|\}$, there are $|a|$ factors $x(-x)$ and $|b|$ factors $y(-y)$ with indices in $[1,k]\setminus J$.
From each pair we adjoin one term to $A$ and the other to $W_J A^{-1}$ such that both sequences have sum zero.
The terms adjoined to either sequence form a zero-sum free sequence, whence every factor contains a term of $W_J$.
Since $|J|+|a|+|b|<k$, Lemma~\ref{lem:exchange} implies that $|J|+|a|+|b|\le |W_J|$, proving \eqref{eq:bound}.
By Lemma~\ref{lem:convert} and $|S|\le4m-2$ there is a positive integer $q$, depending only on $\delta$, such that for some $I\subseteq[1,k]$ we have
\begin{equation}\label{eq:allnorm}
 \sum_{i\notin I}\sum_{g\mid W_i}\|qg\|_m=O(m)\qquad\text{and}\qquad |I|=O(1) \,.
\end{equation}

For $g\in G$ let
\begin{equation}\label{eq:lift}
 v(g)=\frac1q\widetilde{qg}\quad\text{and}\quad
 \tau(g)=\frac{q\widetilde g-\widetilde{qg}}{m}+q\Z^2\ \in\ \Z^2/q\Z^2 \,,
\end{equation}
and for a sequence $A$ over $G$ let $v(A)=\sum_{g\mid A}v(g)$ and $\tau(A)=\sum_{g\mid A}\tau(g)$.
If $\tau(A)=0$, then $v(A)\in\Z^2$ and $v(A)$ represents $\sigma(A)$ modulo $m$.
If $\sigma(A)=0$ and $\sum_{g\mid A}\|v(g)\|_1<m/q$, then $qv(A)\in m\Z^2$ and $\|qv(A)\|_1<m$, whence $v(A)=0$ and $\tau(A)=0$.

Let $\lambda=\min\{\delta/10,1/(5q)\}$.
We enlarge $I$ by all indices $i$ with $\sum_{g\mid W_i}\|v(g)\|_1>\lambda m/2$ or with $v(g)=0$ for some $g\mid W_i$.
By \eqref{eq:allnorm} the number of indices satisfying the first condition is bounded.
Since $v(g)=0$ if and only if $qg=0$, there are at most $q^2$ such elements $g$, and for each of them $\vg_g(U),\vg_g(V)\le q-1$ by minimality.
Thus $|I|=O(1)$, and $v(W_i)=0$ and $\tau(W_i)=0$ for every $i\notin I$.

Let $\emptyset\ne J\subseteq[1,k]\setminus I$ with $\sum_{g\mid W_J}\|v(g)\|_1\le\lambda m$.
We partition the terms $g$ of $W_J$ according to $\tau(g)$ and the signs of the two coordinates of $v(g)$, distinguishing zero from both signs.
If the common value of $\tau(g)$ in a part has order $d$, then this part is a product of subsequences $A$ of length $d$ and a subsequence of length less than $d$.
For each such $A$ we have $\tau(A)=0$ and $\tau(A')\ne0$ for all proper nonempty $A'\mid A$.
Since there are at most $9q^2$ parts and $d\mid q$, fewer than $9q^3$ terms remain.
Their sum under $\tau$ is zero, since $\tau(W_J)=0$, and hence they too can be partitioned into subsequences $A$ minimal with $\tau(A)=0$.

For each $A$ we have $v(A)\in\Z^2$, and we adjoin $\|v(A)\|_1$ terms from $\{\pm x,\pm y\}$ such that the sum of the corresponding vectors is $-v(A)$.
Since $v(W_J)=0$, all the terms adjoined form $r=\tfrac12\sum_A\|v(A)\|_1$ pairs.
We have $2r\le\lambda m$, and at most $\lambda m$ pairs of either type have indices in $J$.
Thus the $r$ pairs can be taken with indices in $[1,k]\setminus J$.
Moreover, $|J|\le q\lambda m$, since $\|v(g)\|_1\ge1/q$ for all $g\mid W_J$, whence $|J|+r<k$.

We show that each of the resulting sequences is minimal zero-sum.
Indeed, the sum is zero by \eqref{eq:lift}, and every zero-sum subsequence has sum zero under both $v$ and $\tau$, since the sum of the norms is at most $2\lambda m<m/q$.
The terms adjoined to $A$ form a zero-sum free sequence and each has residue zero under $\tau$.
Hence a nonempty zero-sum subsequence must contain all of $A$ by the minimality of $A$ with $\tau(A)=0$, and then all the adjoined terms, since the vector sum is zero.
Thus the number of subsequences $A$ is at least $|J|+r$ by Lemma~\ref{lem:exchange}, and consequently
\begin{equation}\label{eq:groupcost}
 2|J|\le\sum_A(2-\|v(A)\|_1) \,.
\end{equation}

Let $A$ be one of the subsequences of length $d$ formed within one part.
Since in each coordinate the nonzero entries have the same sign, we have $v(A)\in\Z^2\setminus\{0\}$ and $\|v(A)\|_1=\sum_{g\mid A}\|v(g)\|_1$.
Thus $2-\|v(A)\|_1>0$ if and only if $\|v(A)\|_1=1$.
Suppose that this is the case.
Then all $v(g)$ with $g\mid A$ lie on one axis and are congruent modulo $\Z^2$ by \eqref{eq:lift}, since the $\tau(g)$ are equal.
Thus they are all equal to one of the vectors $\pm(1/d,0)$ or $\pm(0,1/d)$.
Since $v(g)$ and $\tau(g)$ determine $g$, we have $A=g^d$ with $dg=\pm x$ or $dg=\pm y$.
It follows that $\gcd(d,m)=1$ and $g\in\langle x\rangle\cup\langle y\rangle$, since $(x,y)$ is a basis.
If $d=1$, then $g\in\{\pm x,\pm y\}$, and if $d\ge2$, then $g\notin\{\pm x,\pm y\}$ and the contribution of $A$ is $1\le |A|/2$.

For $J\subseteq[1,k]$ let $n_J=\sum_{i\in J}r_i$ and $l_J=|(W_J)_{\langle x\rangle\cup\langle y\rangle}|-n_J$.
Since the subsequences formed from the fewer than $9q^3$ remaining terms contribute at most $18q^3$, it follows from \eqref{eq:groupcost} that
\begin{equation}\label{eq:localcost}
 2|J|\le n_J+l_J/2+18q^3-\sum_A\big(\|v(A)\|_1-2\big) \,,
\end{equation}
where $J$ satisfies the conditions of \eqref{eq:groupcost} and the sum is taken over the subsequences formed within one part with $\|v(A)\|_1\ge2$.

Every subset of $[1,k]\setminus I$ can be partitioned into a bounded number of sets $J$ with $\sum_{g\mid W_J}\|v(g)\|_1\le\lambda m$.
Indeed, we may add the indices in any order, starting a new set whenever the sum would exceed $\lambda m$.
Then the sum for each set, apart from the last one, is greater than $\lambda m/2$ by the definition of $I$, and the total sum is $O(m)$ by \eqref{eq:allnorm}.
Since $|I|=O(1)$, we obtain $2|J|\le n_J+l_J/2+O(1)$ for every $J\subseteq[1,k]$.

Let $n=\sum_i r_i=\vg_x(E)+\vg_y(E)$ and $l=|S_{\langle x\rangle}|+|S_{\langle y\rangle}|-n$.
Then $n+l\le2m$, and summing \eqref{eq:localcost} over a partition of $[1,k]\setminus I$ as above, we obtain
\[
 2m<2k\le n+l/2+O(1)-\sum_A\big(\|v(A)\|_1-2\big)\le2m-l/2+O(1) \,.
\]
Consequently $l=O(1)$, $k=m+O(1)$, and $\sum_A(\|v(A)\|_1-2)=O(1)$.
Since $n=2m+O(1)$ and $\vg_x(E),\vg_y(E)\le m$, we have $m-\vg_x(E),m-\vg_y(E)=O(1)$.
For $J=\{i\in[1,k]\colon r_i<2\}$ we have $2|J|\le n_J+l_J/2+O(1)\le |J|+O(1)$.
Thus $\sum_{i\in J}(2-r_i)=O(1)$, and since $\sum_i(r_i-2)=n-2k<0$, \eqref{eq:bounded} follows.

It remains to prove \eqref{eq:diagonal}.
In the sum in \eqref{eq:localcost} we have $|A|\le q$, and only $O(1)$ of the subsequences $A$ satisfy $\|v(A)\|_1>2$.
Since in each set $J$ fewer than $9q^3$ terms remain after forming the subsequences within the parts, all but $O(1)$ terms of $\prod_{i\notin I} W_i$ belong to such subsequences $A$ with $\|v(A)\|_1\in\{1,2\}$.
For every $g\mid A$ we have $\|v(g)\|_1\le2$, and there are only boundedly many such elements $g$, since $qv(g)\in\Z^2$ and $v(g),\tau(g)$ determine $g$.

Suppose first that $v(g)$ has just one nonzero coordinate, say the first, and that $g\notin\{\pm x,\pm y\}$.
If $g\in\langle x\rangle$, then $\vg_g(S)\le l=O(1)$.
Otherwise the second coordinate of $g$ has order $s>1$ dividing both $q$ and $m$.
For $g'\in\{g,-g\}$ we have $sg'=rx$ with $r\in[1,m-1]$, since $qg'\ne0$, and $s\mid r$ since $s\mid m$.
Let $a=m-\vg_x(E)$ and $j=\lfloor a/r\rfloor+1$.
Then $j=O(1)$ and $a<jr<m$ for all sufficiently large $m$, since $j=1$ for $r>a$ and $jr\le2a$ otherwise.
If $(g')^{js}\mid E$, then $(g')^{js}x^{m-jr}\mid E$ is a zero-sum sequence of length at most $m$ since $r\ge s$.
But $0<m-jr<\vg_x(E)$, a contradiction to Lemma~\ref{lem:exchange}.
Thus $\vg_g(S)\le\vg_g(E)+\vg_{-g}(E)=O(1)$, and the same argument with $x$ and $y$ interchanged settles the case where only the second coordinate is nonzero.

Suppose now that both coordinates are nonzero.
Then $\|v(A)\|_1=2$, and each coordinate of $v(A)$ has absolute value one.
Since the $d$ entries in either coordinate have the same sign and are congruent modulo $\Z$, they are equal and have absolute value $1/d$.
Thus $A=g^d$ and $dg=\pm x\pm y$, whence $\gcd(d,m)=1$.
Together with $v(W_i)=0$ for $i\notin I$ and \eqref{eq:bounded} this proves the assertion.
\end{proof}

By Lemma~\ref{lem:axes} the number of exceptional factors is bounded.
We show that their total length is bounded as well.

\begin{lemma}\label{lem:length}
Suppose that \eqref{eq:main} and \eqref{eq:abundant} hold.
Then $\max\{|W_i|\colon i\in[1,k]\}=O(1)$.
\end{lemma}

\begin{proof}
Let $h\in\N$ be an upper bound for all $r_i$ and for the number of exceptional factors in Lemma~\ref{lem:axes}.
By \eqref{eq:bounded} and Lemma~\ref{lem:axes} the same $h$ can be used for every factorization of length $k$ in which $x(-x)$ and $y(-y)$ each have multiplicity at least $\delta m/2$.

(i) Let $T=W_i$ with $i\in[1,k]$.
We first show that for every $Z\mid T$ we have
\begin{equation}\label{eq:smallnorm}
 \|\sigma(Z)\|_m\le\delta m/4\quad\Longrightarrow\quad
 \|\sigma(Z)\|_m\le h|Z| \,.
\end{equation}
Suppose that $0<r=\|\sigma(Z)\|_m\le\delta m/4$, and let $P$ be a sequence over $\{\pm x,\pm y\}$ of length $r$ with $\sigma(P)=\sigma(Z)$.
Then $Z$ is a proper subsequence of $T$ and $P$ contains at most one of $x,-x$ and at most one of $y,-y$.
Hence $Z$ and $P$ are zero-sum free, and every factor in a factorization of $Z(-P)$ has the form $A(-B)$, where $1\ne A\mid Z$ and $1\ne B\mid P$.

For each such $A(-B)$ we consider $T$ and $|B|$ pairs with product $B(-B)$, which exist by \eqref{eq:abundant}.
Then $TB(-B)=A(-B)\cdot (TA^{-1})B$, and since $TA^{-1}$ is zero-sum free, each factor of $(TA^{-1})B$ contains a term of $B$.
Thus every factorization of $(TA^{-1})B$ has length at most $|B|$, and hence precisely $|B|$ by Lemma~\ref{lem:exchange}, since $1+|B|<k$.
In the resulting factorization of $S$ of length $k$ there are still at least $\delta m/2$ pairs of each type, whence $|B|\le h$ by the choice of $h$ applied to $A(-B)$.
Since every factor of $Z(-P)$ contains a term of $Z$, summing over the factors of $Z(-P)$ we obtain $r=|P|\le h|Z|$.

(ii) We show that $|\supp(T)|=O(1)$.
We represent the elements of $G$ in $[0,m)^2$ and partition this square into $b=O(1)$ rectangles of diameter at most $\delta m/10$ with respect to $\|\cdot\|_1$.
Suppose that a rectangle contains at least $b$ terms of $T$ and let $g_1\cdot \ldots \cdot g_b\mid T$ consist of $b$ such terms.
Two of the $b+1$ partial sums, including zero, belong to the same rectangle.
Hence there is a nonempty subsequence $Z\mid g_1\cdot \ldots \cdot g_b$ with $\|\sigma(Z)\|_m\le\delta m/10$.
Let $g\mid Z$.
For any further term $g'$ of $T$ in the original rectangle we have $\|\sigma(Zg^{-1}g')\|_m\le\delta m/5$.
By \eqref{eq:smallnorm}, $\|\sigma(Z)\|_m,\|\sigma(Zg^{-1}g')\|_m\le hb$, whence $\|g-g'\|_m\le2hb$.
Thus the number of distinct terms in each rectangle is bounded.

(iii) Assume to the contrary that $|T|\to\infty$ along a subsequence.
By (ii) we may number the distinct terms of $T$ and pass to a subsequence such that each multiplicity is bounded or tends to infinity.
Let $z\mid T$ with $\vg_z(T)\to\infty$.
Then $z\notin\{\pm x,\pm y\}$ by the choice of $h$.
Considering the partial sums of $z^b$ as in (ii), we obtain $j\in[1,b]$ with $0<\|jz\|_m\le hb$ by \eqref{eq:smallnorm} and the minimality of $T$.
For $Z=z^j$, the factor $A(-B)$ in (i) has the form $z^d(-B)$ with $1\le d\le b$ and $1\le |B|\le h$.

We show that for every $s\in\N$ and all sufficiently large $m$ in terms of $s$ there is a factorization of $S$ of length $k$ containing $s$ factors $z^d(-B)$.
After $i$ replacements the product of $T$ and $i|B|$ pairs has a factorization consisting of $i$ factors $z^d(-B)$ and $1+i(|B|-1)$ factors with product $Tz^{-id}B^i$.
For $i\ge1$ each of the latter factors contains a term of $B^i$.
For $i=0$ the assertion holds with $T$.
Suppose that $i<s$.
Since $\vg_z(T)\to\infty$ and $s,d,|B|$ are bounded, one of the latter factors, say $T'$, is divisible by $z^d$.
We replace $T'$ and $|B|$ further pairs with product $B(-B)$ by $z^d(-B)$ and a factorization of $(T'z^{-d})B$.
By the argument in (i) the latter consists of precisely $|B|$ factors, each containing one of the newly adjoined terms of $B$, and all other factors are unchanged.
Since $s|B|\le sh\le\delta m/2$ for all sufficiently large $m$, at least $\delta m/2$ pairs of each type remain throughout, whence the same $h$ suffices.

If $s>h$, then at least one of the $s$ factors $z^d(-B)$ satisfies the conclusion of Lemma~\ref{lem:axes}.
Hence $|B|=2$ and the vector corresponding to $z$ is $(\pm1/e,\pm1/e)$ for some $e\mid q$ as in \eqref{eq:diagonal}.
Since the vector sum of $z^d(-B)$ is zero, $B$ contains one term from each of $\{x,-x\}$ and $\{y,-y\}$, and $e=d$.
Since $d\mid q$, we have $qz=(q/d)(\pm x\pm y)$, so this vector coincides with $v(z)$ in \eqref{eq:lift} for all sufficiently large $m$.

(iv) We now obtain a contradiction to the minimality of $T$.
For $z$ as in (iii) let $f$ be the linear form on $\Q^2$ with value one at the two signed unit vectors corresponding to the terms of $B$.
We have $f(v(z'))\ge0$ for every $z'\mid T$ with $\vg_{z'}(T)\to\infty$.
Indeed, by (iii) both coordinates of $v(z')$ have absolute value $1/d'$ for some $d'\mid q$.
If $f(v(z'))<0$, then $d'z'=-dz$ by \eqref{eq:diagonal}, whence $z^d(z')^{d'}$ is a proper nonempty zero-sum subsequence of $T$, a contradiction.

Let $a$ be an upper bound for the total number of terms in $T$ whose multiplicities are bounded, and let $s>a+h$.
By (iii) there are $s+1$ factors with product $Tz^{-sd}B^s$, each containing a term of $B$.
At least one of them contains none of the at most $a$ terms of bounded multiplicity in $T$ and satisfies the conclusion of Lemma~\ref{lem:axes}.
Thus the sum of the values of $f$ in this factor is positive, a contradiction to the fact that its vector sum is zero.
\end{proof}

\begin{lemma}\label{lem:four}
Suppose that \eqref{eq:main} and \eqref{eq:abundant} hold.
Then there is an $\epsilon\in\{1,-1\}$ such that, apart from $O_\delta(1)$ terms, all terms of $S$ belong to factors $W_i$ of one of the following four forms
\[
 x(-x),\quad y(-y),\quad W=x(\epsilon y)(-x-\epsilon y),\quad -W \,.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:length} the exceptional factors in Lemma~\ref{lem:axes} have bounded total length.
Thus we may restrict our attention to the factors $W_i$ with $r_i=2$ in which every $g\in\supp(W_i)\setminus\{\pm x,\pm y\}$ satisfies \eqref{eq:diagonal} and the sum of the corresponding vectors is zero.
For $\gcd(d,m)=1$ and $w\in G$ let $w/d$ denote the unique element $g\in G$ with $dg=w$.
Let $z=x+y$ and $w=x-y$.
By \eqref{eq:diagonal}, apart from $\pm x,\pm y$, the only possible terms are $\pm z/d$ and $\pm w/d$, where $d\mid q$ and $\gcd(d,m)=1$.
In particular, by Lemma~\ref{lem:length} there are only boundedly many distinct factors $W_i$ under consideration.

We first show that $\vg_{-z}(E)=0$ and that, for $d\ge2$, both $\vg_{-z/d}(E)<d$ and $\vg_{z/d}(E)<d$.
Indeed, if $(-z/d)^d\mid E$, then $(-z/d)^dxy\mid E$ is a zero-sum subsequence of length $d+2\le m$ for all sufficiently large $m$, a contradiction to Lemma~\ref{lem:exchange} since $\vg_x(E)>1$.
Suppose that $d\ge2$ and let $j_0\in[1,d-1]$ with $j_0\equiv m\pmod d$.
Then $(z/d)^{j_0}x^{(m-j_0)/d}y^{(m-j_0)/d}$ has length at most $m$ and sum zero, since $d$ times the sum is zero and $\gcd(d,m)=1$.
By \eqref{eq:bounded}, $(m-j_0)/d<\min\{\vg_x(E),\vg_y(E)\}$, whence $\vg_{z/d}(E)<j_0$ by Lemma~\ref{lem:exchange}.
We omit the factors containing any of these boundedly many terms, taking into account the change of sign in passing from $V$ to $-V$.

By \eqref{eq:bounded} there is an $a\in\N$, depending only on $\delta$, such that $2a>\max\{m-\vg_x(E),m-\vg_y(E)\}$.
Suppose first that $\vg_z(E)\ge a$.
If $g=\pm w/d$ divides $E$ for some $d\ge2$, let $r\in[1,m-1]$ with $g=rw$.
Then $dr\equiv\pm1\pmod m$, whence $\min\{r,m-r\}\ge(m-1)/q$.
Thus $g z x^{m-r-1}y^{r-1}\mid E$ is a zero-sum subsequence of length $m$ with $0<m-r-1<\vg_x(E)$, a contradiction to Lemma~\ref{lem:exchange}.
If $\vg_w(E)\ge a$, then $z^a w^a x^{m-2a}\mid E$ yields the same contradiction.
Interchanging $x$ and $y$, we obtain $\vg_{-w}(E)<a$.
Thus we may omit all factors containing a term $\pm w/d$.
If $\vg_z(E)<a$, we may omit all factors containing $z$ or $-z$ instead.

It remains to exclude the denominators $d\ge2$ in the latter case.
Let $l$ denote the number of remaining factors of length greater than two.
In each of these factors the two terms from $\{\pm x,\pm y\}$ are $x,-y$ or $-x,y$, since the sum of their vectors is a multiple of $(1,-1)$ and cannot be zero by minimality.
Hence, by \eqref{eq:bounded}, each of the two pairs $x(-x)$ and $y(-y)$ has multiplicity $(m-l)/2+O(1)$ among the remaining factors.
Let $b$ be the smaller of these two multiplicities.
Then $b\ge\delta m-O(1)$.
Let $c_0$ be a constant such that $b\ge(m-l)/2-c_0$ and such that $q$ times the number of distinct remaining factors plus $q$ is at most $c_0$.
If $l\le4c_0$, we may omit all $l$ factors.
So we assume that $l>4c_0$.

Let $d\ge2$ be one of the possible denominators, $j_0\in[1,d-1]$ with $j_0\equiv m\pmod d$, and $N=(m-j_0)/d$.
We show that fewer than $j_0$ of the remaining factors are divisible by $w/d$.
Assume to the contrary that, after relabeling, $w/d\mid W_i$ for $i\in[1,j_0]$.
Let $f\colon\Q^2\to\Q$ be the linear form with $f(v(x))=1$ and $f(v(y))=-1$, where $v$ is as in \eqref{eq:lift}.
Then $f(v(g))\ne0$ for every term $g$ of the remaining factors.
For each of the $l$ factors $W_i$ of length greater than two let $P_i$ consist of the terms $g$ with $f(v(g))>0$.
We have $v(P_i)=c_i(1,-1)$ with $c_i\ge1$ and $qc_i\in\Z$.
Indeed, either $x(-y)\mid P_i$ or $(-x)y\mid W_iP_i^{-1}$, and $v(P_i)=-v(W_iP_i^{-1})$.
Moreover, the $c_i$ are bounded by Lemma~\ref{lem:length}.

Among these $l$ factors, apart from $W_1,\ldots,W_{j_0}$, we form groups of $q$ equal factors, omitting fewer than $q$ of each kind.
For every such group the sum of the corresponding $c_i$ is an integer and the sum of the $\sigma(P_i)$ equals this integer times $w$ in $G$, since each denominator divides $q$ and is coprime to $m$.
The sum of the $c_i$ over all groups is at least $l-c_0$.
We show that there is a union $J$ of groups of indices such that $c=\sum_{i\in J}c_i$ satisfies $0\le N-c\le b$.
If $b\ge N$, then $J=\emptyset$ will do.
Otherwise $b+l-c_0\ge m/2+l/2-2c_0>m/2\ge N$.
Since the sum in each group is bounded and $b\to\infty$, the first partial sum of the group sums which is at least $N-b$ is at most $N$.

Let $h=|J|$, whence $h\le c=O(h)$.
The product of $W_1\cdot \ldots \cdot W_{j_0}$, $W_J$ and $N-c$ pairs of each type has the subsequence
\[
 (w/d)^{j_0}\bigg(\prod_{i\in J}P_i\bigg)x^{N-c}(-y)^{N-c}
\]
of sum $j_0(w/d)+Nw=0$ in $G$.
Its complement in this product also has sum zero.
The number of original factors is $h+2(N-c)+j_0\le2N+j_0\le m<k$ and is bounded below by a positive constant times $m$, since $m=dN+j_0$, $d\le q$ and $c=O(h)$.

In factorizations of the two zero-sum sequences, only $O(1)$ factors contain a term from $W_1\cdot \ldots \cdot W_{j_0}$ by Lemma~\ref{lem:length}.
In every other factor $A$, the integers $qf(v(g))$ with $g\mid A$ are either all positive or all negative.
Since $qv(A)\in m\Z^2$, we have $\sum_{g\mid A}|qf(v(g))|\ge m$.
But $\|v(g)\|_1\le2$ for every term under consideration and $|S|\le4m-2$, whence the total number of factors is bounded, a contradiction to Lemma~\ref{lem:exchange}.

Interchanging $x$ and $y$, we obtain the same bound for the number of factors divisible by $-w/d$.
Thus, apart from a bounded number of factors, every factor of length greater than two contains two terms from $\{\pm x,\pm y\}$ and all its other terms belong to $\{\pm(x+\epsilon y)\}$ for the same $\epsilon\in\{1,-1\}$.
Since no two terms of such a factor are opposite and the vector sum is zero, it is equal to $W$ or $-W$, as asserted.
\end{proof}

By Lemma~\ref{lem:four}, it remains to consider a product $F$ of bounded length.

\begin{lemma}\label{lem:end}
Let $\delta>0$, $K\in\N$, and suppose that \eqref{eq:main} holds.
Suppose further that, for a basis $(x,y)$ of $G$ with $xy\mid U$ and $(-x)(-y)\mid V$, the factorization in \eqref{eq:main} has, after relabeling, the form
\[
 S=(x(-x))^{p_1}(y(-y))^{p_2}W^{l_1}(-W)^{l_2}F,\qquad W=x(\epsilon y)(-x-\epsilon y),
\]
where $\epsilon\in\{1,-1\}$, $p_1,p_2\ge\delta m$ and $F$ is the product of the remaining factors, with $|F|\le K$.
Then, for all sufficiently large $m$ depending only on $\delta$ and $K$, we have $m=2t$ for some $t\in\N$ and \eqref{eq:inverse} holds with respect to the basis $(x,y)$.
\end{lemma}
\begin{proof}
Assume to the contrary that the assertion fails for a sequence of integers $m$ tending to infinity.
Let $x_1=x$, $x_2=y$, $l=l_1+l_2$ and, for $i\in[1,2]$, let $a_i=\vg_{x_i}(U)$, $b_i=\vg_{-x_i}(V)$ and $d_i=m-a_i-b_i$.
Let $d=d_1+d_2$.
Since $U,V\in\A(G)$ and $\min\{|U|,|V|\}>m$, we have $-x_i\nmid U$ and $x_i\nmid V$.
Thus $a_i+b_i=\vg_{x_i}(E)\ge 2p_i+l$ and, by Part~2 of Lemma~\ref{lem:exchange}, $0\le d_i\le m-2p_i-l$.
Since $p_1+p_2+l\ge k-|F|>m-K$, it follows that $m-2p_i-l=O(1)$ for $i\in[1,2]$.

(i) We first show that $d\ge1$.
Suppose that $d=0$ and let $U'=U(x^{a_1}y^{a_2})^{-1}$.
For $i\in[1,2]$ we have $\sigma(x_i^{a_i})=\sigma((-x_i)^{b_i})$ and $a_i+b_i=m<k$.
Hence, by Part~2 of Lemma~\ref{lem:exchange}, we may interchange $x_i^{a_i}$ and $(-x_i)^{b_i}$.
Since an interchange for $i=1$ changes neither $k$ nor the two powers for $i=2$, both interchanges can be made successively.
Thus, for $A_i\in\{x_i^{a_i},(-x_i)^{b_i}\}$, we have $U'A_1A_2\in\A(G)$ and $|U'A_1A_2|\ge k$ by \eqref{eq:size}.
In particular, $|U'|\ge k-\min\{a_1,b_1\}-\min\{a_2,b_2\}\ge1$.

Let $g\mid U'$.
Since $a_i+b_i=m$, we have $-g=s_1x+s_2y$ with $s_i\in[-b_i,a_i]$ for $i\in[1,2]$.
Hence, for some $A_1,A_2$ as above, $gA_1A_2$ has a zero-sum subsequence containing $g$, whence $U'=g$ by the minimality of $U'A_1A_2$.
Thus $m\le k-1\le\min\{a_1,b_1\}+\min\{a_2,b_2\}\le m$, whence $a_i=b_i=m/2$ for $i\in[1,2]$.
Similarly, $|V((-x)^{b_1}(-y)^{b_2})^{-1}|=1$.
Since $\sigma(U)=\sigma(V)=0$, the remaining term of both $U$ and $V$ is $(m/2)(x+y)$, a contradiction to our assumption.

(ii) We next show that, for every $g\mid F$, the distance of each of the two coordinates of $g$ from $(m/2)\Z$ is bounded.
Passing to a subsequence if necessary, we may assume that either $l$ is bounded or $l\to\infty$.
In the former case we include $W^{l_1}(-W)^{l_2}$ in $F$ and replace $K$ by $K+3\sup l$ along this subsequence.
Thus we may assume that $l=0$ or $l\to\infty$.
Let $F=F_UF_V$, where $F_U\mid U$ and $F_V\mid V$ are the parts of $F$ in the factorization $S=UV$.

For $A\mid F$, let $\sigma(A)=s_1x+s_2\epsilon y$ with $|s_i|\le m/2$ for $i\in[1,2]$.
We assert that
\[
 |s_1|+|s_2|\le |F|\quad\text{if}\quad |s_i|\le p_i\ \text{for}\ i\in[1,2]\quad\text{and}\quad |s_1|+|s_2|<p_1+p_2+l.
\]
This is clear if $F=1$.
Otherwise there is a sequence of sum $\sigma(A)$ consisting of one term from each of $|s_i|$ pairs $x_i(-x_i)$ for $i\in[1,2]$.
Adjoining this sequence to $FA^{-1}$ and the complementary terms of the pairs to $A$, we obtain two zero-sum sequences.
Since $(x,y)$ is a basis and $|s_i|<m$, every minimal zero-sum sequence in a factorization of either of them contains a term of $F$.
The product of $F$ and the $|s_1|+|s_2|$ pairs is a proper subproduct of the factorization in \eqref{eq:main}.
Hence Part~1 of Lemma~\ref{lem:exchange} implies the assertion.

Suppose first that $l=0$.
Then $p_i=m/2+O(1)$ for $i\in[1,2]$.
It follows from the assertion that, for every $A\mid F$, either $|s_1|+|s_2|=O(1)$ or $|s_i|=m/2+O(1)$ for some $i\in[1,2]$.
Since $\sigma(F_U)=-p_1x-p_2y$ and $\sigma(F_V)=p_1x+p_2y$, both coordinates of each of these sums differ from $m/2$ by $O(1)$ modulo $m$.
Let $g\mid F_U$ and suppose that one coordinate of $g$ differs from $m/2$ by $O(1)$ modulo $m$.
Then the corresponding coordinate of $\sigma(F_Ug^{-1})$ is bounded modulo $m$.
By the assertion for $A=F_Ug^{-1}$, the other coordinate of $\sigma(F_Ug^{-1})$, and hence also that of $g$, has bounded distance from $(m/2)\Z$.
The same argument holds for $g\mid F_V$.

Suppose next that $l\to\infty$, and let $t_i=\max\{0,|s_i|-p_i\}$ for $i\in[1,2]$.
If $t_1=t_2=0$, then $|s_1|+|s_2|\le |F|$.
We show that otherwise $t_1+t_2\ge l$.
Assume to the contrary that $0<t_1+t_2<l$.
We first take one term from each of $\min\{|s_i|,p_i\}$ pairs $x_i(-x_i)$ with the sign prescribed by $s_i$ in the basis $(x,\epsilon y)$.
Since each of $W$ and $-W$ has proper subsequences with sums $\pm x$, $\pm\epsilon y$ and $\pm(x+\epsilon y)$, we can obtain the sum $\sigma(A)$ by adjoining proper subsequences of $r<l$ triples.
Indeed, if $s_1s_2\ge0$, we use $\min\{t_1,t_2\}$ sums of the form $\pm(x+\epsilon y)$ and $|t_1-t_2|$ sums of the form $\pm x$ or $\pm\epsilon y$, whence $r=\max\{t_1,t_2\}$.
If $s_1s_2<0$, we use $t_1$ sums of the form $\pm x$ and $t_2$ sums of the form $\pm\epsilon y$, whence $r=t_1+t_2$.

We adjoin the terms thus obtained to $FA^{-1}$ and the complementary terms to $A$.
With respect to the basis $(x,\epsilon y)$, let $\varphi\colon G\to\Z/m\Z$ be the projection onto a coordinate with $t_i=\max\{t_1,t_2\}$ if $s_1s_2\ge0$, and the difference of the two coordinates if $s_1s_2<0$.
Replacing $\varphi$ by $-\varphi$ if necessary, we may assume that the sum taken from each triple has image $\overline{1}$.
Since $\varphi(W)=\varphi(-W)=\overline{1}\cdot\overline{0}\cdot(-\overline{1})$, the nonzero images of the terms adjoined to $FA^{-1}$ are all $\overline{1}$ and those for $A$ are all $-\overline{1}$.
In each sequence there are at most $p_1+p_2+r<p_1+p_2+l\le m$ such terms.
Thus a nonempty zero-sum subsequence containing no term of $F$ consists of terms in $\ker\varphi$ and, by the independence of $x$ and $y$, contains a term of a triple.
Each triple has precisely one term in $\ker\varphi$, whence at most $r$ factors contain no term of $F$.
Since $r<l$, it follows by Part~1 of Lemma~\ref{lem:exchange} that
\[
 \delta m+r\le\min\{|s_1|,p_1\}+\min\{|s_2|,p_2\}+r\le |F|+r,
\]
a contradiction.

Hence, if $t_1+t_2>0$, then $t_1+t_2\ge l$.
Since $2p_i+l=m+O(1)$, we have $t_i\le l/2+O(1)$, whence $t_i=l/2+O(1)$ and $|s_i|=m/2+O(1)$ for $i\in[1,2]$.
In particular, if $l\to\infty$, then for every $g\mid F$ either both coordinates are bounded modulo $m$ or both differ from $m/2$ by $O(1)$ modulo $m$.

(iii) We return to the basis $(x,y)$.
By (ii), for every $g\in\supp(F(-F)x(-x)y(-y))$ we have
\[
 g\equiv u(g)+\frac m2\rho(g)\pmod{m\Z^2},\qquad
 u(g)\in\tfrac12\Z^2,\quad \|u(g)\|_1=O(1),\quad \rho(g)\in C_2^2,
\]
where the two coordinates of $\rho(g)$ are represented by $0$ and $1$.
For $m$ sufficiently large, $u(g)$ and $\rho(g)$ are uniquely determined, whence $u(-g)=-u(g)$ and $\rho(-g)=\rho(g)$.
We denote the elements of $C_2^2$ by $00,10,01,11$ and extend $u$ and $\rho$ additively to sequences.
If $u(T)=(s,t)$ and $\rho(T)=(\rho_1,\rho_2)$, then $s+(m/2)\rho_1,t+(m/2)\rho_2\in\Z$.
In particular, if $|T|$ is bounded, then $u(T)$ is bounded and $\sigma(T)=0$ if and only if $u(T)=0$ and $\rho(T)=00$.
Thus $u(F)=0$ and $\rho(F)=00$.

Let $R$ be the subsequence of $F_U(-F_V)$ consisting of all terms distinct from $x$ and $y$.
Since $\rho(-g)=\rho(g)$ and $\rho(x)=\rho(y)=00$, we have $\rho(R)=\rho(F)=00$.
For $T\mid R$ with $u(T)=(s,t)$ we distinguish the following cases.

If $\rho(T)=00$, $T\ne1$ and either $T\mid F_U$ or $T\mid -F_V$, then $s>0$ or $t>0$.
Indeed, otherwise $Tx^{-s}y^{-t}$ is a zero-sum subsequence of $E$ of bounded length.
If $s=t=0$, this contradicts the minimality of $U$ or $V$, and otherwise it contradicts Part~2 of Lemma~\ref{lem:exchange}, since $-s<m-d_1$ and $-t<m-d_2$.

If $\rho(T)=11$ and $|T|=1$, then $s+t\le0$.
Otherwise $s+t\ge1$, since $s+t\in\Z$.
Now $m/2-s\in[1,m-d_1-1]$ and $m/2-t\in[1,m-d_2-1]$.
Thus $Tx^{m/2-s}y^{m/2-t}$ is a zero-sum subsequence of $E$ of length $1+m-s-t\le m<k$, a contradiction to Part~2 of Lemma~\ref{lem:exchange}.

If $\rho(T)=10$, then $1\le t\le d_2-1$.
Indeed, if $l\to\infty$, then $\rho(g)\in\{00,11\}$ for every $g\mid R$ by (ii), whence $\rho(T)\ne10$.
Thus $l=0$ and $E=x^{m-d_1}y^{m-d_2}R$.
Since $\rho(R)=00$, $\sigma(E)=0$ and $u(R)$ and $d$ are bounded, we obtain $u(R)=(d_1,d_2)$.
If $t\le0$, then $Tx^{m/2-s}y^{-t}$ is a zero-sum subsequence of $E$ of length $m/2+O(1)<k$ with $0<m/2-s<m-d_1$, a contradiction to Part~2 of Lemma~\ref{lem:exchange}.
Hence $t\ge1$.
Since $\rho(RT^{-1})=10$ and $u(RT^{-1})=(d_1-s,d_2-t)$, it follows that $d_2-t\ge1$.
Interchanging the two coordinates, we obtain $1\le s\le d_1-1$ if $\rho(T)=01$.

(iv) We derive a contradiction by constructing a factorization of $S$ of length in $[3,m]$.
Since $\rho(R)=00$, there is a factorization $R=T_1\cdot \ldots \cdot T_h$ such that, for every $j\in[1,h]$, the residues of the terms of $T_j$ form a minimal zero-sum sequence over $C_2^2$.
If $R=1$, we take $h=0$.
Let $T_j=A_jB_j$ according as the terms belong to $F_U$ or to $-F_V$, and let $w_j=u(A_j)-u(B_j)$.
Since $\rho(A_j(-B_j))=\rho(T_j)=00$, we have $w_j\in\Z^2$ and $\sigma(A_j(-B_j))$ is represented by $w_j$.

To each $A_j(-B_j)$ we adjoin $\|w_j\|_1$ terms from the pairs $x(-x)$ and $y(-y)$ with vector sum $-w_j$.
This is possible since $\sum_j\|w_j\|_1=O(1)$ and $\min\{p_1,p_2\}\ge\delta m$.
The resulting zero-sum sequences are minimal.
Indeed, by (iii) every nonempty zero-sum subsequence has residue $00$ and vector sum zero.
Since the adjoined terms form a zero-sum free sequence, it must contain a term of $A_j(-B_j)$, hence all of $A_j(-B_j)$ by minimality over $C_2^2$, and then all the adjoined terms.

Apart from the $l$ triples, the remaining terms belong to $\{\pm x,\pm y\}$ and form pairs, since $u(F)=0$ and the vector sum of each of the $h$ sequences is zero.
There are at least $\delta m-O(1)$ such pairs, whence the length of the factorization exceeds two and is at least $k$ by \eqref{eq:main}.
Since $a_1+b_1+a_2+b_2=2m-d$ and each triple contains two terms from $\{\pm x,\pm y\}$, we obtain
\[
 l+\frac{2m-d-2l-\sum_{j=1}^h\|w_j\|_1}{2}+h
 =m+\frac{1}{2}\Big(\sum_{j=1}^h(2-\|w_j\|_1)-d\Big)\ge k.
\]

We show that $T_1,\ldots,T_h$ can be chosen such that $\sum_{j=1}^h(2-\|w_j\|_1)<d+2$.
If $|T_j|=1$, then $\|w_j\|_1\ge2$, since the term of $T_j$ is distinct from $0,\pm x$ and $\pm y$.
Among the terms of $R$ belonging to $F_U$ and, independently, among those belonging to $-F_V$, we form as many pairs of terms with equal nonzero residues as possible.
For each $T_j$ so obtained, $\|w_j\|_1=\|u(T_j)\|_1\ge2$.
Indeed, if $u(T_j)=(s,t)$, then by (iii) we have $t\ge2$ if both terms have residue $10$ and $s\ge2$ if both terms have residue $01$.
If both terms have residue $11$, then $\max\{s,t\}\ge1$ and $s+t\le0$, whence $\|u(T_j)\|_1\ge2$.

Each of $10,01,11$ now occurs at most twice and, since the sum of the remaining residues is $00$, the three multiplicities are all odd or all even.
In the former case there is one further $T_j$ of length three with $2-\|w_j\|_1\le2$.
If all three multiplicities are two, the three terms from $F_U$ form one $T_j$ and those from $-F_V$ another.
For each of them $u(T_j)\ne0$ by (iii), whence $2-\|w_j\|_1\le1$.
In the remaining even cases there are at most two further $T_j$ of length two.
If there are two, their distinct nonzero residues generate $C_2^2$, whence $R$ has subsequences of residues $10$ and $01$.
Thus $d_1,d_2\ge2$ by (iii) and the two summands have sum at most $4\le d$.
Since $d\ge1$ by (i), in all cases $\sum_j(2-\|w_j\|_1)<d+2$, a contradiction to $k\ge m+1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:inverse}]
Let $m$ be sufficiently large and let $S=UV=W_1\cdot \ldots \cdot W_k$ be as in \eqref{eq:main} with \eqref{eq:order} maximal in the lexicographic order.
By Theorems~\ref{th:main} and~\ref{th:basis}, \eqref{eq:abundant} holds for some absolute constant $\delta\in(0,1/4)$ and some basis $(x,y)$ of $G$ with $xy\mid U$ and $(-x)(-y)\mid V$.
By Lemma~\ref{lem:four}, the product of all $W_i$ distinct from $x(-x),y(-y),W$ and $-W$ has length bounded in terms of $\delta$.
Hence $m$ is even and \eqref{eq:inverse} holds by Lemma~\ref{lem:end}, whence $\Lset(UV)=\{2,m+1\}$ by the construction in Section~\ref{sec:pre}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:exact}, Part~2]
By Proposition~\ref{small:exact} and Lemma~\ref{lem:catenary}, it suffices to determine $\daleth(G)$ for all sufficiently large $m$.
By Part~1, $\daleth(G)\ge2\lfloor m/2\rfloor+1$.
If $k>m$ in \eqref{eq:main}, then $m$ is even and $k=m+1$ by Theorem~\ref{th:inverse}.
Thus $\daleth(G)=2\lfloor m/2\rfloor+1$ and the assertion follows by Lemma~\ref{lem:catenary}.
\end{proof}

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}